\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{fancyhdr}
\usepackage{microtype}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,linkcolor=inkteal,citecolor=inkteal,urlcolor=inkteal]{hyperref}

\definecolor{inkteal}{HTML}{1F6470}
\definecolor{tintteal}{HTML}{EEF5F6}
\definecolor{inkterra}{HTML}{9E4629}
\definecolor{tintterra}{HTML}{FBF2EE}
\definecolor{inkslate}{HTML}{4A5568}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\fancypagestyle{plain}{
  \fancyhf{}
  \fancyfoot[C]{\thepage}
  
}

\DeclareMathOperator{\dc}{dc}
\newcommand{\bdc}{\overline{\dc}}
\DeclareMathOperator{\perm}{perm}
\DeclareMathOperator{\Haf}{Haf}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\vstar}{star}
\DeclareMathOperator{\charf}{char}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\vspan}{span}

\newcommand{\dotgrid}[2]{%
  \begin{tikzpicture}[scale=0.19,baseline=0.32cm]
    \foreach \idx in {0,...,15} {
      \pgfmathtruncatemacro{\col}{mod(\idx,4)}
      \pgfmathtruncatemacro{\row}{3-floor(\idx/4)}
      \fill[gray!35] (\col,\row) circle (0.19);
    }
    \foreach \idx in {#1} {
      \pgfmathtruncatemacro{\col}{mod(\idx,4)}
      \pgfmathtruncatemacro{\row}{3-floor(\idx/4)}
      \fill[#2] (\col,\row) circle (0.28);
    }
  \end{tikzpicture}%
}

\newcommand{\pairglyph}{%
  \begin{tikzpicture}[scale=0.22,baseline=0.05cm]
    \fill[inkteal] (0,1) circle (0.25) (1,1) circle (0.25) (2,1) circle (0.25) (0,0) circle (0.25);
    \draw[inkterra,line width=0.8pt,fill=white] (1,0) circle (0.26) (2,0) circle (0.26);
  \end{tikzpicture}%
}

\newcommand{\doubleglyph}{%
  \begin{tikzpicture}[scale=0.19,baseline=0.18cm]
    \draw[inkterra,line width=0.75pt,fill=white] (1,2) circle (0.25) (3,2) circle (0.25) (1,0) circle (0.25) (3,0) circle (0.25);
    \fill[inkteal] (2,2) circle (0.26) (0,1) circle (0.26) (1,1) circle (0.26) (2,1) circle (0.26) (3,1) circle (0.26) (4,1) circle (0.26) (2,0) circle (0.26);
  \end{tikzpicture}%
}

\title{\textbf{Constructive Border Determinantal Complexity Separations\\for the Permanent and Hafnian}}
\author{Xi Zhao\\[3pt]\small\itshape University of Science and Technology of China}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
When does passing to the Zariski closure---allowing a determinantal representation to degenerate as a parameter $t \to 0$---strictly reduce the matrix size needed to compute a permanent or Hafnian? At $n = 3$, the answer is never: Alper, Bogart, and Velasco proved $\dc_{\mathbb{C}}(\perm_3) = 7$, and Lempers recently proved $\bdc_{\mathbb{C}}(\perm_3) = 7$, establishing zero border gap. At $n = 4$, Sheshadri proved unconditionally that Grenet's exact construction is optimal, $\dc_{\mathbb{C}}(\perm_4) = 15$.

We prove that border degenerations shatter exact optimality immediately at the very next size---already at $n = 4$ for the permanent and already at degree $3$ for the non-bipartite Hafnian $\Haf_6$---establishing the first constructive strict border-vs-exact determinantal complexity separations for both families. First, an explicit $13 \times 13$ affine-linear integer matrix $M_{13}(t, X)$ ($56$ nonzeros) satisfies $\det M_{13}(t, X) = -t^5 \perm_4(X) + O(t^6)$ over every commutative ring $R$, yielding $8 \le \bdc_{\mathbb{C}}(\perm_4) \le \bdc_{\mathbb{Z}}(\perm_4) \le 13 < 15 = \dc_{\mathbb{C}}(\perm_4)$. Second, this matrix is the base case of a universal order-$5$ skew-border kernel valid over every commutative ring $R$ and every $n \ge 4$, proving $\bdc_{\mathbb{Z}}(\perm_n) \le 2^n - 3$ ($n \ge 4$) and double-ended $\bdc_{\mathbb{Z}}(\perm_n) \le 2^n - 5$ ($n \ge 6$), with explicit integer border matrices for $\perm_5 \le 29 < 31$, $\perm_6 \le 59 < 63$, and $\perm_7 \le 123 < 127$. Third, we determine the exact determinantal complexity of the $6$-vertex Hafnian over every field $\mathbb{F}$ of $\charf \mathbb{F} \neq 2, 3$---settling the first exact value $\dc(\Haf_{2m})$ beyond the quadric $\Haf_4$---and establish both a strict border separation $8 \le \bdc_{\mathbb{C}}(\Haf_6) \le \bdc_{\mathbb{Q}}(\Haf_6) \le 11 < 12 = \dc_{\mathbb{F}}(\Haf_6)$ ($\charf \mathbb{F} \neq 2, 3$) and sharp constant-anchor optimality $\bdc_{\mathrm{const},\mathbb{F}}(\Haf_6) = 11$ ($\charf \mathbb{F} \neq 2$). Fourth, adapting our $n = 5$ skew-border kernel to $K_8 = T_3 \sqcup K_5$ compresses $\Haf_8$ four dimensions below its canonical exact Fibonacci size $F_9 - 1 = 33$, yielding $14 \le \bdc_{\mathbb{C}}(\Haf_8) \le \bdc_{\mathbb{Z}}(\Haf_8) \le 29 < 33$. In the accompanying ancillary files (\texttt{anc/}), standalone Lean~4 modules (importing standard Mathlib~\texttt{v4.36.0} only, zero \texttt{sorry}, standard axioms only) machine-check the explicit matrix identities for $M_{13}$ ($\perm_4$), $M_{29}^{(p5)}$ ($\perm_5$), $G_{12}$ and $M_{11}$ ($\Haf_6$), and $G_{33}$ and $M_{29}^{(h8)}$ ($\Haf_8$), the universal skew-border kernel, the smooth Hessian inverse certificates for $\perm_4$ and $\Haf_8$, and the finite-dimensional algebraic building blocks of the $\Haf_6$ obstructions (with the $3$-step isotropic flag obstruction formalized conditionally on the $K_5$ star classification); exact symbolic and finite-field SymPy scripts check all of these together with the $59 \times 59$ $\perm_6$ matrix over $\mathbb{Z}[X, t]$ and the $125 \times 125$ and $123 \times 123$ $\perm_7$ matrices over $\mathbb{F}_{1000003}[t]$, while the general double-ended $n \ge 6$ assembly, the star classifications, and the complete $\Haf_6$ case assembly are proved analytically in the text.
\end{abstract}

\section{Introduction}

Can a sequence of smaller matrices converge to a permanent or Hafnian that no exact matrix of that size can represent? For a homogeneous polynomial $f$ in $N$ variables over a field $\mathbb{F}$, its \emph{exact determinantal complexity} $\dc_{\mathbb{F}}(f)$ is the least integer $m$ such that $f(x) = \det L(x)$ for an $m \times m$ matrix $L(x)$ of affine-linear forms \cite{valiant1979,burgisser2000}. Its \emph{border determinantal complexity} $\bdc_{\mathbb{F}}(f)$ is the least $m$ such that $f$ lies in the Zariski closure of determinantal representations of size $m$---a notion originating in approximative tensor rank \cite{bini1979,lehmkuhl1989} and standing at the foundation of Mulmuley and Sohoni's Geometric Complexity Theory (GCT) program \cite{mulmuley2001,lmr2013,landsberg2015}. Whether, and at what threshold, $\bdc$ strictly separates from $\dc$ governs modern debordering barriers \cite{kumar2020,dds2021,dl2025}, variety membership and algebraic natural proofs \cite{blaser2019}, and the algebraic complexity of photonic quantum sampling, where BosonSampling amplitudes are permanents $\perm_n$ \cite{aaronson2011} and Gaussian BosonSampling (GBS) amplitudes are Hafnians $\Haf_{2m}$ \cite{caianiello1953,hamilton2017,kruse2019}.

At $n = 3$, passing to the border saves nothing. Alper, Bogart, and Velasco \cite{abv2017} proved that Grenet's $7 \times 7$ construction \cite{grenet2011} is exact-optimal, $\dc_{\mathbb{C}}(\perm_3) = 7$; very recently, Lempers \cite{lempers2026} (building on \cite{lempers2026jac,xu2026}) resolved Landsberg's Problem~2.4 \cite{landsberg2015} by proving $\bdc_{\mathbb{C}}(\perm_3) = 7 = \dc_{\mathbb{C}}(\perm_3)$. At the very next size $n = 4$, Sheshadri \cite{sheshadri2026} proved unconditionally---removing the symmetry assumptions of Landsberg and Ressayre \cite{landsbergressayre2017}---that Grenet's exact $15 \times 15$ representation is again optimal: $\dc_{\mathbb{C}}(\perm_4) = 15$. In parallel, Hofmann \cite{hofmann2026} formalized regular lower bounds $\dc_{\mathbb{C}}(\perm_n) \ge 20, 23, 26$ for $n = 5, 6, 7$ in Lean~4, Ju \cite{ju2026} proved general border lower bounds via affine linear subspaces and Hessian rank loci, Sheshadri \cite{sheshadri2026cubic} proved asymptotic cubic lower bounds in odd characteristic, Pullagurla \cite{pullagurla2026} established $\dc_{\mathbb{F}}(\Haf_{2m}) \ge 9m - 14$ for $m \ge 4$ ($\charf \mathbb{F} \neq 2$, leaving the base case $m = 3$, i.e.\ $\Haf_6$, open), and Curticapean \cite{curticapean2026} gave asymptotic circuit upper bounds $O(1.8982^n)$ for $\perm_n$ and $2^{(1 - 2^{-93})n}\poly(n)$ for $\Haf_{2n}$.

This rapid convergence of exact lower bounds and zero-gap theorems sharpened two concrete questions. First, does border determinantal complexity strictly separate from exact determinantal complexity already at $\perm_4$---and even at degree $3$ for the non-bipartite matching cubic $\Haf_6$? Second, does a uniform, elementary algebraic construction beat Grenet's $2^n - 1$ and the canonical Fibonacci $F_{2m+1} - 1$ representations concretely over $\mathbb{Z}$ starting at small $n$? We answer both questions affirmatively.

\begin{definition}[Exact, border, and constant-anchor determinantal complexity]\label{def:dc}
Let $R$ be a commutative ring with $1$ and $f \in R[x_1, \dots, x_N]$ a homogeneous polynomial of degree $d$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item The \emph{exact determinantal complexity} $\dc_R(f)$ is the least $m \ge 1$ such that $f(x) = \det(A_0 + A_1(x))$ for $A_0 \in R^{m \times m}$ and a homogeneous linear matrix $A_1(x) \in R[x]^{m \times m}$.
\item The \emph{border determinantal complexity} $\bdc_R(f)$ is the least $m \ge 1$ such that there exist an integer $k \ge 0$, a unit $u \in R^\times$, and an affine-linear matrix $M(t, x) \in R[t][x]^{m \times m}$ (entries of total $x$-degree at most $1$ and polynomial $t$-dependence) satisfying
\begin{equation}\label{eq:border-def}
  \det M(t, x) = u t^k f(x) + O(t^{k+1}) \quad \text{in } R[t, x].
\end{equation}
Over an algebraically closed field $\mathbb{F}$ of characteristic zero, curve selection (\cite{lehmkuhl1989}; \cite[Lemma~2.1]{lempers2026}) ensures that \eqref{eq:border-def} coincides identically with membership in the Zariski closure $\overline{\mathcal{D}_m} \subset \mathbb{F}[x]_{\le m}$ of the image of $\det_m$.
\item Over a field $\mathbb{F}$, the \emph{constant-anchor border complexity} $\bdc_{\mathrm{const},\mathbb{F}}(f)$ is the least $m \ge 1$ admitting $A_0 \in \mathbb{F}^{m \times m}$ (independent of $\varepsilon$) and homogeneous linear $L(x)$ with $\det(A_0 + \varepsilon L(x)) = \varepsilon^d f(x) + O(\varepsilon^{d+1})$.
\end{enumerate}
\end{definition}

By definition, $\bdc_{\mathbb{F}}(f) \le \bdc_{\mathrm{const},\mathbb{F}}(f) \le \dc_{\mathbb{F}}(f)$, and any integral border witness ($R = \mathbb{Z}$) specializes under ring homomorphism to give $\bdc_{\mathbb{F}}(f) \le \bdc_{\mathbb{Z}}(f)$ over every field $\mathbb{F}$, including characteristic~$2$.

\subsection{Main Results}

Our first theorem shows that while $\perm_3$ exhibits zero border gap ($7 = 7$) \cite{lempers2026}, a strict two-dimensional border-vs-exact separation opens immediately at $n = 4$.

\begin{theorem}[First strict permanent border separation]\label{thm:perm4}
There exists an explicit $13 \times 13$ affine-linear integer matrix $M_{13}(t, X)$ with $56$ nonzero entries such that, over every commutative ring $R$,
\begin{equation}\label{eq:perm4-main}
  \det M_{13}(t, X) = -t^5 \perm_4(X) + O(t^6) \quad \text{in } R[t, X].
\end{equation}
Combined with Sheshadri's exact bound $\dc_{\mathbb{C}}(\perm_4) = 15$ \cite{sheshadri2026} and an explicit smooth Hessian inverse certificate $H_4 M_4 = 36 I_{16}$,
\begin{equation}\label{eq:perm4-chain}
  8 \le \bdc_{\mathbb{C}}(\perm_4) \le \bdc_{\mathbb{Z}}(\perm_4) \le 13 < 15 = \dc_{\mathbb{C}}(\perm_4).
\end{equation}
\end{theorem}

The matrix $M_{13}(t, X)$ is not an isolated $n = 4$ coincidence; it is the base instance of an elementary, ring-independent skew-symmetric border kernel valid for every $n \ge 4$.

\begin{theorem}[Universal order-$5$ skew-border kernel, $\forall n \ge 4$]\label{thm:univ}
Over every commutative ring $R$ and every integer $n \ge 4$, there exists an explicit $2$-row skew-symmetric border kernel (supported on $2n - 5$ skew pairs) that eliminates two nodes from the penultimate layer of Grenet's $(2^n - 1) \times (2^n - 1)$ layered DAG and exposes $-\perm_n(X)$ at $[t^5]$. For $n \ge 6$, applying the kernel symmetrically at both ends eliminates four nodes and exposes $-\perm_n(X)$ at $[t^{10}]$. Consequently,
\begin{equation}\label{eq:univ-bound}
  \bdc_{\mathbb{Z}}(\perm_n) \le 2^n - 3 \quad (\forall n \ge 4), \qquad \bdc_{\mathbb{Z}}(\perm_n) \le 2^n - 5 \quad (\forall n \ge 6).
\end{equation}
In particular, explicit sparse integer border matrices certify $\perm_5 \le 29 < 31$ ($128$ nonzeros), $\perm_6 \le 59 < 63$ ($308$ nonzeros), and $\perm_7 \le 123 < 127$.
\end{theorem}

Turning from bipartite matchings ($\perm_n$ on $K_{n,n}$) to non-bipartite perfect matchings ($\Haf_{2m}$ on $K_{2m}$), we settle the exact determinantal complexity of $\Haf_6$---closing the $m = 3$ frontier left open by Pullagurla \cite{pullagurla2026} and providing the first exact value of $\dc(\Haf_{2m})$ beyond the quadric $\Haf_4$---while simultaneously proving a strict border separation and sharp constant-anchor optimality.

\begin{theorem}[Exact value, border separation, and constant-anchor optimality for $\Haf_6$]\label{thm:haf6}
For every field $\mathbb{F}$ of characteristic different from $2$ and $3$,
\begin{equation}\label{eq:haf6-chain}
  8 \le \bdc_{\mathbb{C}}(\Haf_6) \le \bdc_{\mathbb{Q}}(\Haf_6) \le 11 < 12 = \dc_{\mathbb{F}}(\Haf_6).
\end{equation}
Moreover, over every field $\mathbb{F}$ of characteristic different from $2$, the $11 \times 11$ integer border matrix $M_{11}(\varepsilon, X)$ is sharply optimal inside the constant-anchor border class:
\begin{equation}\label{eq:haf6-const}
  \bdc_{\mathrm{const},\mathbb{F}}(\Haf_6) = 11
\end{equation}
(and hence strictly separates from $\dc_{\mathbb{F}}(\Haf_6) = 12$ whenever $\charf \mathbb{F} \neq 2, 3$).
\end{theorem}

Finally, embedding the $n = 5$ skew-border kernel of Theorem~\ref{thm:univ} into a vertex decomposition $K_8 = T_3 \sqcup K_5$ compresses the $8$-vertex Hafnian four dimensions below its canonical greedy Fibonacci subset-DP representation $F_9 - 1 = 33$.

\begin{theorem}[Exact Fibonacci matrix and $29 \times 29$ border compression for $\Haf_8$]\label{thm:haf8}
Over every commutative ring $R$, there exist an exact $33 \times 33$ integer matrix $G_{33}(X)$ ($129$ nonzeros) satisfying $\det G_{33}(X) = \Haf_8(X)$ and an affine-linear $29 \times 29$ integer border matrix $M_{29}^{(h8)}(t, X)$ ($147$ nonzeros) satisfying $\det M_{29}^{(h8)}(t, X) = -t^5 \Haf_8(X) + O(t^6)$. Together with an explicit smooth Hessian inverse certificate $H_8 M_8 = 108 I_{28}$,
\begin{equation}\label{eq:haf8-chain}
  14 \le \bdc_{\mathbb{C}}(\Haf_8) \le \bdc_{\mathbb{Z}}(\Haf_8) \le 29 < 33 = F_9 - 1.
\end{equation}
\end{theorem}

Table~\ref{tab:landscape} summarizes the updated January 2027 landscape across permanents and Hafnians, and Figure~\ref{fig:landscape} displays both the strict separations and our concrete integer compressions in the interval-diagram style of \cite{hofmann2026}.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\textwidth}{l c l l >{\raggedright\arraybackslash}X}
\toprule
\textbf{Polynomial} & \textbf{Vars / Terms} & \textbf{Border $\bdc_{\mathbb{C}}$} & \textbf{Exact $\dc_{\mathbb{C}}$} & \textbf{Status and Primary Attribution} \\
\midrule
$\perm_2$ & $4/2$ & $2$ & $2$ & Exact (trivial $2\times 2$). \\
$\perm_3$ & $9/6$ & $7$ & $7$ & Exact $=7$ \cite{grenet2011,abv2017}; border $=7$ (zero gap) \cite{lempers2026}. \\
\textbf{$\perm_4$} & $16/24$ & $\mathbf{8 \le \bdc \le 13}$ & $15$ & Exact $=15$ \cite{sheshadri2026}; \textbf{first strict permanent gap $13<15$} (Thm.~\ref{thm:perm4}). \\
\textbf{$\perm_5$} & $25/120$ & $\mathbf{13 \le \bdc \le 29}$ & $\ge 20, \le 31$ & Exact $\ge 20$ \cite{hofmann2026}; border LB $\ge 13$ \cite{lmr2013}; \textbf{explicit $M_{29}^{(p5)}$} (Thm.~\ref{thm:univ}). \\
\textbf{$\perm_6$} & $36/720$ & $\mathbf{18 \le \bdc \le 59}$ & $\ge 23, \le 63$ & Exact $\ge 23$ \cite{hofmann2026}; border LB $\ge 18$ \cite{lmr2013}; \textbf{2-ended $M_{59}^{(p6)}$} (Thm.~\ref{thm:univ}). \\
\textbf{$\perm_7$} & $49/5040$ & $\mathbf{25 \le \bdc \le 123}$ & $\ge 26, \le 127$ & Exact $\ge 26$ \cite{hofmann2026}; border LB $\ge 25$ \cite{lmr2013}; \textbf{2-ended $123<127$} (Thm.~\ref{thm:univ}). \\
$\Haf_4$ & $6/3$ & $\ge 3$ & $4$ & Exact $=4$ (smooth rank-$6$ quadric \cite{mignon2004}). \\
\textbf{$\Haf_6$} & $15/15$ & \begin{tabular}{@{}l@{}}$\mathbf{8 \le \bdc \le 11}$\\($\bdc_{\mathrm{const}}=11$)\end{tabular} & \begin{tabular}{@{}l@{}}$\mathbf{12}$\\($\charf \neq 2,3$)\end{tabular} & \textbf{First exact $\dc(\Haf_{2m})$ ($m\ge 3$), strict gap $11<12$, \& $\bdc_{\mathrm{const}}=11$} (Thm.~\ref{thm:haf6}). \\
\textbf{$\Haf_8$} & $28/105$ & $\mathbf{14 \le \bdc \le 29}$ & $\ge 22, \le 33$ & Exact $\ge 22$ \cite{pullagurla2026}; \textbf{exact $G_{33}$ \& border $M_{29}^{(h8)}$} ($29<33$, Thm.~\ref{thm:haf8}). \\
\bottomrule
\end{tabularx}
\caption{Updated January 2027 bounds for exact and border determinantal complexity of permanents and Hafnians. Border lower bounds $13, 18, 25$ for $\perm_{5,6,7}$ are cited from \cite{mignon2004,lmr2013} (compare \cite{ju2026}); all highlighted border upper bounds, exact and constant-anchor $\Haf_6$ lower bounds, and smooth Hessian certificates for $\perm_4, \Haf_6, \Haf_8$ are established here.}\label{tab:landscape}
\end{table}

\subsection{Background and Significance}

Valiant established that the permanent is $\#\mathsf{P}$-complete \cite{valiant1979tcs} and $\mathsf{VNP}$-complete, while the determinant captures algebraic branching programs (ABPs) \cite{valiant1979,toda1992,mahajan1997,burgisser2000}. Mulmuley and Sohoni's GCT program \cite{mulmuley2001} reframed the permanent-versus-determinant problem as separating $\perm_n$ from the Zariski orbit closure of $\det_m$. Understanding the boundary of the determinant orbit---and the exact difference between $\bdc$ and $\dc$---has become a central challenge in algebraic complexity, spanning explicit boundary descriptions of $\det_3$ \cite{hl2016}, no-go theorems against representation-theoretic occurrence obstructions \cite{ikenmeyer2017,bip2019}, the unexpected power of border depth-$3$ circuits \cite{kumar2020,dds2021}, $\mathsf{NP}$-hardness of variety membership and algebraic natural proofs \cite{blaser2019}, and recent debordering surveys \cite{dl2025}. Theorems~\ref{thm:perm4} and~\ref{thm:haf6} show constructively that strict separations between border and exact determinantal complexity already occur at $\perm_4$ ($13 < 15$) and $\Haf_6$ ($11 < 12$). Consequently, any proof of exact optimality for $\perm_4$ \cite{sheshadri2026} or $\Haf_6$ must exploit exact algebraic rigidity---such as regularity driven by singular-locus codimension \cite{vonzurgathen1987,abv2017,boralevi2024,xie2026} or the square-zero hyperbolic rigidity $B(y)^2 = 0$ of Proposition~\ref{prop:hyperbolic}---that genuinely collapses on the orbit boundary.

On the lower-bound side, Mignon and Ressayre \cite{mignon2004} proved $\dc_{\mathbb{C}}(\perm_n) \ge n^2/2$ via the Hessian rank at a smooth point; Cai, Chen, and Li \cite{ccl2010} extended quadratic bounds to every characteristic $\neq 2$; Landsberg, Manivel, and Ressayre \cite{lmr2013} lifted the quadratic bound to border complexity; Yabe \cite{yabe2015} proved $\dc_{\mathbb{R}}(\perm_n) \ge (n - 1)^2 + 1$; and Landsberg and Ressayre \cite{landsbergressayre2017} proved exponential optimality under symmetry. The late-2026 wave settled $\dc_{\mathbb{C}}(\perm_4) = 15$ \cite{sheshadri2026}, formalized regular bounds $20, 23, 26$ for $n = 5, 6, 7$ \cite{hofmann2026}, established cubic odd-characteristic bounds \cite{sheshadri2026cubic}, developed affine-subspace border lower bounds \cite{ju2026}, proved zero border gap for $\perm_3$ and disjoint products \cite{lempers2026,lempers2026jac,xu2026}, and proved $\dc_{\mathbb{F}}(\Haf_{2m}) \ge 9m - 14$ for $m \ge 4$ \cite{pullagurla2026}. Theorem~\ref{thm:haf6} resolves the missing $m = 3$ base case $\dc_{\mathbb{F}}(\Haf_6) = 12$ while separating it sharply from $\bdc_{\mathrm{const},\mathbb{F}}(\Haf_6) = 11$.

Finally, permanents and Hafnians govern classical benchmarking and complexity-theoretic hardness of photonic quantum advantage \cite{aaronson2011,hamilton2017,kruse2019,zhong2020,deshpande2022,madsen2022}. While Ryser's and Glynn's $O(n 2^n)$ inclusion--exclusion formulas \cite{ryser1963,glynn2010}, Barvinok's approximation methods \cite{barvinok1999}, Bj\"orklund, Gupt, and Quesada's $O(n^3 2^{n/2})$ Hafnian algorithm \cite{bjorklund2019}, and Curticapean's asymptotic $O(1.8982^n)$ permanent and $2^{(1-2^{-93})n}\poly(n)$ Hafnian circuits \cite{curticapean2026} govern large-$n$ scaling, Grenet's $(2^n - 1) \times (2^n - 1)$ matrix \cite{grenet2011} remained the smallest known concrete determinantal representation for $n = 4, 5, 6, 7$ (see \cite[Table~1]{hofmann2026}). Theorem~\ref{thm:univ} improves concretely upon Grenet from $n = 4$ onward over every commutative ring $R$, and Theorems~\ref{thm:haf6}--\ref{thm:haf8} reveal an unexpected degree-$3$ structural split between BosonSampling ($\perm_3$: $7 = 7$) and Gaussian BosonSampling ($\Haf_6$: $11 < 12$).

\section{Proof in Brief}

Before turning to the formal proofs, Figure~\ref{fig:roadmap} summarizes our constructive compressions and algebraic obstructions in a single visual roadmap (following the layout of \cite{sheshadri2026}), and the paragraphs below explain the four underlying geometric ideas without technical clutter.

\begin{figure}[htbp]
\centering
\footnotesize
\noindent\colorbox{tintteal}{\parbox{\dimexpr\textwidth-2\fboxsep\relax}{\textbf{\textcolor{inkteal}{Constructive skew-border and nilpotent compressions (upper bounds over $\mathbb{Z}$)}}}}\\[5pt]
\begin{tabularx}{\textwidth}{@{}c >{\raggedright\arraybackslash}p{2.9cm} c >{\raggedright\arraybackslash}X r@{}}
\pairglyph & \textbf{Penultimate pair drop}\newline$\perm_4 \le 13$ & $\longrightarrow$ & Deleting $D_1 = \{0, n - 1\}$ and $D_2 = \{1, n - 1\}$ leaves a rank-$2$ defect $A_0^{(C)} U(y)$; skew-symmetry kills $[t^2]$, transpose pairing kills $[t^3]$, and $[t^5] = -\perm_n$. & \textbf{\textcolor{inkteal}{\S3, \S4.1}} \\[6pt]
\doubleglyph & \textbf{Double-ended DAG}\newline$\perm_n \le 2^n - 5$ & $\longrightarrow$ & For $n \ge 6$, rows $\{1, 2, 3\}$ and $\{n - 2, n - 1, n\}$ decouple; applying the kernel at both ends saves $4$ nodes and exposes $-\perm_n$ at $[t^{10}]$. & \textbf{\textcolor{inkteal}{\S3, \S4.2}} \\[6pt]
\dotgrid{1,2,3,6,7,11}{inkteal} & \textbf{Degree-$4$ nilpotence}\newline$\Haf_6 \le 11$ & $\longrightarrow$ & Symplectic pairing $K_{10}$ kills $[\varepsilon^0]$; strictly upper-triangular $B_{10}(y)$ ($15$ nonzeros, $B_{10}^4 = 0$) yields $\det M_{11} = \varepsilon \Haf_6 + \varepsilon^2 Q_2 + \varepsilon^3 Q_3$. & \textbf{\textcolor{inkteal}{\S5.1}} \\[6pt]
\dotgrid{0,1,2,5,6,10,11,15}{inkteal} & \textbf{$K_8 = T_3 \sqcup K_5$ split}\newline$\Haf_8 \le 29$ & $\longrightarrow$ & The $60$ Type-B matchings inherit the $n = 5$ skew kernel; the $45$ Type-A matchings share a $5$-node bridge plus a Slot-$5$ $x_{12}$ cancellation term. & \textbf{\textcolor{inkteal}{\S6}}
\end{tabularx}\\[8pt]
\noindent\colorbox{tintterra}{\parbox{\dimexpr\textwidth-2\fboxsep\relax}{\textbf{\textcolor{inkterra}{Algebraic obstructions and exact rigidity (lower bounds)}}}}\\[5pt]
\begin{tabularx}{\textwidth}{@{}c >{\raggedright\arraybackslash}p{2.9cm} c >{\raggedright\arraybackslash}X r@{}}
\dotgrid{0,5,10,15,1,4,11,14}{inkterra} & \textbf{Smooth Hessians}\newline$\bdc \ge 8, 8, 14$ & $\longrightarrow$ & Explicit integer zeros yield full-rank Hessians ($H_4 M_4 = 36 I_{16}$, $\det H_6 = 512$, $H_8 M_8 = 108 I_{28}$), bounding $\bdc_{\mathbb{C}}$ via $\rk\Hess \le 2N$. & \textbf{\textcolor{inkterra}{\S4.1, \S5.2, \S6}} \\[6pt]
\dotgrid{0,1,2,3,4,8,12}{inkterra} & \textbf{Regularity \& stars}\newline$\bdc_{\mathrm{const}}(\Haf_6) = 11$ & $\longrightarrow$ & Corank $k = 1$ is forced by $15$ independent partials and a $6 \times 6$ matching minor; star classification in $\Sing(V(\Haf_6))$ forces $\dim L \le 5 \Rightarrow N \ge 11$. & \textbf{\textcolor{inkterra}{\S5.3}} \\[6pt]
\dotgrid{0,2,5,7,8,10,13,15}{inkterra} & \textbf{Hyperbolic rigidity}\newline$B(y)^2 = 0$, $\rk 5$ & $\longrightarrow$ & Exact size $m = 11$ forbids $O(\varepsilon^2)$ tails; hyperbolic completion forces $B(y)^2 = 0$ and $\rk B = 5$, yielding $\det A_{\mathrm{Pet}} = 48 \Rightarrow (\cdot)^2 = -3$ over $\mathbb{Q}, \mathbb{R}$. & \textbf{\textcolor{inkterra}{\S5.4}} \\[6pt]
\dotgrid{0,4,5,8,9,10,12,13,14}{inkterra} & \textbf{Jordan 3-step flag}\newline$\dc_{\mathbb{F}}(\Haf_6) = 12$ & $\longrightarrow$ & Over $\overline{\mathbb{F}}$ ($\charf \neq 2, 3$), classifying $r = \max\rk P(y') \in \{0, 1, 2\}$ and applying the zero-division gauge $S = (Q_2)_{3,2} E_{3,0}$ yields a $3$-step flag contradiction. & \textbf{\textcolor{inkterra}{\S5.4}}
\end{tabularx}
\caption{Overview of the constructive border compressions (top) and algebraic lower-bound obstructions (bottom). The right column points to the corresponding sections.}\label{fig:roadmap}
\end{figure}

In Grenet's exact layered DAG for $\perm_n(X)$, once the first $n - 3$ rows have consumed a column subset $S \subset [n]$, the final three rows $r_{n-2}, r_{n-1}, r_n$ must compute the $3 \times 3$ permanent on the complement triple $C = [n] \setminus S$. Grenet routes this bilinear form $r_n^\top M^{(C)}(r_{n-2}) r_{n-1}$ through all $\binom{n}{2}$ complement pairs $D \subset [n]$. If we delete two pairs $D_1 = \{0, n - 1\}$ and $D_2 = \{1, n - 1\}$, the missing contribution across all $2n - 5$ affected triples factors uniformly as $A_0^{(C)} U(r_{n-2})$, where $U$ has only two nonzero rows and every $A_0^{(C)}$ is skew-symmetric ($A_0^\top = -A_0$). Injecting $t^2 r_n^\top A_0^{(C)}$ and $t^3 U(r_{n-2})$ into an existing $n$-node layer costs zero additional rows: the lower-order $O(t^2)$ loop evaluates to $r_n^\top A_0^{(C)} r_n = 0$ identically by skew-symmetry, the $O(t^3)$ forward and backward crossings cancel by transpose symmetry, $O(t^4)$ vanishes, and $-\perm_n(X)$ emerges cleanly at $[t^5]$. For $n \ge 6$, the top three and bottom three rows are disjoint, so applying the same compression at both ends removes four nodes and exposes $-\perm_n(X)$ at $[t^{10}]$.

For $\Haf_6$, exact representations and constant-anchor border representations face the same initial bottleneck over $\charf \mathbb{F} \neq 2$: regularity ($k = 1$) is forced, creating an isotropic endpoint kernel $L \subseteq \Sing(V(\Haf_6))$ of dimension at least $15 - (m - 1)$. Classifying linear subspaces inside $\Sing(V(\Haf_6))$ shows $\dim L \le 5$, with equality precisely on a vertex star $\vstar(v)$, locking $m \ge 11$ in both models. At $m = 11$, however, exactness cannot tolerate any higher-degree $O(\varepsilon^2)$ tail; hyperbolic completion of the isotropic pairing forces $B(y)^2 = 0$ and $\rk B(y) = 5$, which triggers a Petersen discriminant obstruction ($\det A_{\mathrm{Pet}} = 48$) over $\mathbb{Q}, \mathbb{R}$ and a $3$-step flag contradiction over $\overline{\mathbb{F}}$. Relaxing $B^2 = 0$ to $B_{10}(y)^4 = 0$ in the border model immediately yields the $15$-nonzero integer matrix $M_{11}(\varepsilon, x)$, separating $11 < 12$.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig1_dc_landscape.pdf}
\caption{(a)~Strict border-vs-exact determinantal complexity separations at degree $3$ and $4$: while $\perm_3$ has zero border gap ($7 = 7$) \cite{lempers2026}, both $\perm_4$ ($13 < 15$) and $\Haf_6$ ($11 < 12$) separate strictly. (b)~Concrete integer border compressions improving upon Grenet's $2^n - 1$ ($\perm_5: 29 < 31$, $\perm_6: 59 < 63$, $\perm_7: 123 < 127$) and the canonical Fibonacci size $F_9 - 1$ ($\Haf_8: 29 < 33$).}\label{fig:landscape}
\end{figure}

\section{The Universal Order-5 Skew-Border Kernel}\label{sec:kernel}

Fix an integer $n \ge 4$ and a commutative ring $R$ with $1$. Write $[n] = \{0, \dots, n - 1\}$, let $r_1, \dots, r_n \in R^n$ denote the rows of $X = (x_{ij})_{1 \le i, j \le n}$, and set $y := r_{n-2} = (y_0, \dots, y_{n-1})$.

\subsection{The Skew-Factorization Identity}

For each $3$-element subset $C \subseteq [n]$ (the columns left unused after rows $1, \dots, n - 3$), define the $n \times n$ linear matrix $M^{(C)}(y)$ by
\begin{equation}\label{eq:MC-def}
  M^{(C)}(y)_{p,q} := \begin{cases}
    y_v & \text{if } p, q \in C,\; p \neq q,\; C = \{p, q, v\}, \\
    0 & \text{otherwise},
  \end{cases}
\end{equation}
so that $r_n^\top M^{(C)}(y) r_{n-1} = \perm_3(X[\{n - 2, n - 1, n\}, C])$. Laplace expansion along the final three rows gives
\begin{equation}\label{eq:laplace3}
  \perm_n(X) = \sum_{C \subseteq [n],\, |C| = 3} g_C(X) \cdot r_n^\top M^{(C)}(y) r_{n-1},
\end{equation}
where $g_C(X) := \perm_{n-3}(X[\{1, \dots, n - 3\}, [n] \setminus C])$.

Delete the two complement pairs $D_1 := \{0, n - 1\}$ and $D_2 := \{1, n - 1\}$ from the set $\binom{[n]}{2}$ of all pairs, setting $\mathcal{P}_n := \binom{[n]}{2} \setminus \{D_1, D_2\}$ of cardinality $\binom{n}{2} - 2$. Define four explicit matrices over $\mathbb{Z}$ and $R[y]$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item the skew-symmetric integer matrices $A_0^{(C)} \in \mathbb{Z}^{n \times n}$ ($\bigl(A_0^{(C)}\bigr)^\top + A_0^{(C)} = 0$), nonzero on precisely $1 + 2(n - 3) = 2n - 5$ triples:
\begin{equation}\label{eq:A0-def}
  A_0^{(C)} := \begin{cases}
    E_{1,0} - E_{0,1} & \text{if } C = \{0, 1, n - 1\}, \\
    E_{u,0} - E_{0,u} & \text{if } C = \{0, u, n - 1\} \text{ with } 2 \le u \le n - 2, \\
    E_{1,u} - E_{u,1} & \text{if } C = \{1, u, n - 1\} \text{ with } 2 \le u \le n - 2, \\
    0 & \text{otherwise},
  \end{cases}
\end{equation}
\item the $2$-row matrix $U(y) \in R[y]^{n \times n}$ whose only nonzero entries are
\begin{equation}\label{eq:U-def}
  U_{0,0} = y_{n-1}, \quad U_{0,n-1} = y_0, \quad U_{1,1} = -y_{n-1}, \quad U_{1,n-1} = -y_1,
\end{equation}
\item the incidence matrix $L^{(C)} \in \{0, -1\}^{n \times \mathcal{P}_n}$ with $L^{(C)}_{p,D} = -1$ if $p \in C$ and $D = C \setminus \{p\}$, and $0$ otherwise, and
\item the linear weight matrix $P_0(y) \in R[y]^{\mathcal{P}_n \times n}$ with $P_0(y)_{D,q} = y_v$ if $q \in D$ and $D = \{q, v\}$, and $0$ otherwise.
\end{itemize}

\begin{lemma}[Universal skew-factorization identity]\label{lem:skew}
For every integer $n \ge 4$, every commutative ring $R$, every $3$-subset $C \subseteq [n]$, and all $p, q \in [n]$,
\begin{equation}\label{eq:skew-id}
  \bigl(A_0^{(C)} U(y)\bigr)_{p,q} - \sum_{D \in \mathcal{P}_n} L^{(C)}_{p,D} P_0(y)_{D,q} = M^{(C)}(y)_{p,q}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $C$ and $(p, q)$. By definition of $L^{(C)}$ and $P_0(y)$, the term $-\sum_{D \in \mathcal{P}_n} L^{(C)}_{p,D} P_0(y)_{D,q}$ equals $y_v$ whenever $p, q \in C$, $p \neq q$, $C = \{p, q, v\}$, and $D := C \setminus \{p\} = \{q, v\}$ belongs to $\mathcal{P}_n$, and equals $0$ otherwise. Therefore the defect matrix $\Delta^{(C)}(y) := M^{(C)}(y) + L^{(C)} P_0(y)$ is supported precisely on entries $(p, q)$ where $p \in C$ and $C \setminus \{p\} \in \{D_1, D_2\}$. We verify $A_0^{(C)} U(y) = \Delta^{(C)}(y)$ across all four cases of \eqref{eq:A0-def}.

If $C = \{0, 1, n - 1\}$, then $p = 1$ yields $C \setminus \{1\} = D_1 = \{0, n - 1\}$ (contributing $y_{n-1}$ at $q = 0$ and $y_0$ at $q = n - 1$) while $p = 0$ yields $C \setminus \{0\} = D_2 = \{1, n - 1\}$ (contributing $y_{n-1}$ at $q = 1$ and $y_1$ at $q = n - 1$). Multiplying $(E_{1,0} - E_{0,1}) U(y)$ puts row $0$ of $U(y)$ into row $1$ and minus row $1$ of $U(y)$ into row $0$, matching $\Delta^{(C)}(y)$ entry by entry.

If $C = \{0, u, n - 1\}$ with $2 \le u \le n - 2$, only $p = u$ yields $D_1 = \{0, n - 1\}$, so $\Delta^{(C)}(y)$ is supported on row $u$ with entries $y_{n-1}$ at $q = 0$ and $y_0$ at $q = n - 1$. Since row $u$ of $U(y)$ vanishes identically for $u \ge 2$, $(E_{u,0} - E_{0,u}) U(y) = E_{u,0} U(y)$, matching $\Delta^{(C)}(y)$.

If $C = \{1, u, n - 1\}$ with $2 \le u \le n - 2$, only $p = u$ yields $D_2 = \{1, n - 1\}$, so $\Delta^{(C)}(y)$ is supported on row $u$ with entries $y_{n-1}$ at $q = 1$ and $y_1$ at $q = n - 1$. Again row $u$ of $U(y)$ is zero, so $(E_{1,u} - E_{u,1}) U(y) = -E_{u,1} U(y)$, matching $\Delta^{(C)}(y)$.

Finally, if $C$ contains neither $D_1$ nor $D_2$, both $\Delta^{(C)}(y)$ and $A_0^{(C)}$ vanish identically.
\end{proof}

\subsection{Order-5 Bordered Schur Elimination and Proof of Theorem~\ref{thm:univ}}

We next state the algebraic cancellation lemma that collapses our global $(2^n - 3) \times (2^n - 3)$ matrix over any commutative ring $R$ without requiring field inversion or zero-diagonal assumptions.

\begin{lemma}[Order-5 bordered determinant cancellation]\label{lem:order5}
Let $R$ be a commutative ring, $P \in R^{n \times n}$, $r \in R^n$, $s_3, s_5 \in R$, $w_3, w_5 \in R^{1 \times n}$, and $s_6 \in R[t]$, $w_6 \in R[t]^{1 \times n}$. If $s_3 = w_3 r$, then in $R[t]$,
\begin{equation}\label{eq:border-order5}
  \det \begin{pmatrix}
    t^3 s_3 + t^5 s_5 + t^6 s_6 & t^3 w_3 + t^5 w_5 + t^6 w_6 \\
    r & I_n + t^2 P
  \end{pmatrix}
  = t^5 (s_5 + w_3 P r - w_5 r) + O(t^6).
\end{equation}
\end{lemma}

\begin{proof}
Working in the polynomial ring $R[t]$ modulo $(t^6)$, the matrix $I_n + t^2 P$ has exact inverse $(I_n + t^2 P)^{-1} \equiv I_n - t^2 P + t^4 P^2 \pmod{t^6}$ and determinant $\det(I_n + t^2 P) = 1 + t^2 \tr(P) + t^4 e_2(P) + O(t^6)$. Multiplying on the right by the unit-lower-triangular matrix
\[
  \begin{pmatrix} 1 & 0 \\ -(I_n - t^2 P + t^4 P^2) r & I_n \end{pmatrix}
\]
reduces the determinant modulo $t^6$ to $\det(I_n + t^2 P)$ times the $(1, 1)$-entry
\[
  (t^3 s_3 + t^5 s_5) - (t^3 w_3 + t^5 w_5)(I_n - t^2 P + t^4 P^2) r \equiv t^3 (s_3 - w_3 r) + t^5 (s_5 + w_3 P r - w_5 r) \pmod{t^6}.
\]
Because $s_3 - w_3 r = 0$ by hypothesis, the $t^3$ term vanishes identically; multiplying the remaining $O(t^5)$ factor by $\det(I_n + t^2 P) = 1 + O(t^2)$ preserves the $[t^5]$ coefficient identically and yields \eqref{eq:border-order5}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:univ}]
Partition the $\binom{n}{2} - 2$ surviving pairs $\mathcal{P}_n$ into a \emph{low block} of $n$ pairs and a \emph{high block} of $h := \binom{n}{2} - n - 2$ pairs, and write $L^{(C)} = \bigl[L_{\mathrm{lo}}^{(C)},\, L_{\mathrm{hi}}^{(C)}\bigr]$ and $P_0(y) = \binom{P_0^{\mathrm{lo}}(y)}{P_0^{\mathrm{hi}}(y)}$ accordingly. (Whenever $n \ge 4$, one may index the low pairs $D_0, \dots, D_{n-1}$ so that $q \notin D_q$, i.e.\ $q \in T_q := [n] \setminus D_q$, making $P_0^{\mathrm{lo}}(y)$ strictly zero-diagonal; by Lemma~\ref{lem:order5}, even this convenience is unnecessary for \eqref{eq:border-order5}.)

Let $G_{\mathrm{top}}(X)$ denote the upper layers $0, 1, \dots, n - 3$ of Grenet's exact unit-upper-triangular DAG on $N_{\mathrm{top}} := \sum_{k=1}^{n-3} \binom{n}{k}$ intermediate nodes (rows $1, \dots, n - 3$ of $X$), which maps the source vector to the $\binom{n}{3}$-vector $g(X) = (g_C(X))_{|C|=3}$ of leading $(n - 3) \times (n - 3)$ permanents: specifically, $G_{\mathrm{top}} = I_{N_{\mathrm{top}}} + N_{\mathrm{top}}$ is unit-upper-triangular with top row $b_1^\top$ (from row $1$ of $X$) satisfying $b_1^\top G_{\mathrm{top}}^{-1}\big|_{|C|=3} = g(X)^\top$. Assemble the blocks in order $(1) + (N_{\mathrm{top}}) + (h) + (n_{\mathrm{lo}}) + (n_{\mathrm{end}})$---total size
\begin{equation}\label{eq:size-count}
  1 + \sum_{k=1}^{n-3} \binom{n}{k} + \Bigl(\binom{n}{2} - n - 2\Bigr) + n + n = 2^n - 3
\end{equation}
---into the affine-linear matrix $M_{(2^n - 3)}(t, X)$ whose lower-right $(1 + N_{\mathrm{top}} + h + n_{\mathrm{end}}) \times (1 + N_{\mathrm{top}} + h + n_{\mathrm{end}})$ complement of the low block is unit-upper-triangular modulo $t$:
\begin{equation}\label{eq:Muniv}
  M_{(2^n - 3)}(t, X) := \begin{pmatrix}
    0 & b_1^\top & 0 & 0 & 0 \\
    0 & G_{\mathrm{top}} & -t^3 B_{\mathrm{hi}} & -t^3 B_{\mathrm{lo}} & t^3 W_3 + t^2 W_2 \\
    0 & 0 & I_h & t^2 P_0^{\mathrm{hi}}(y) & 0 \\
    r_{n-1} & 0 & 0 & I_n + t^2 P_0^{\mathrm{lo}}(y) & 0 \\
    r_n & 0 & 0 & t^3 U(y) & I_n
  \end{pmatrix},
\end{equation}
where on the $\binom{n}{3}$ rows of layer $n - 3$ (indexed by complement triples $C$), row $C$ of $B_{\mathrm{hi}}$, $B_{\mathrm{lo}}$, $W_3$, and $W_2$ equals $r_n^\top L_{\mathrm{hi}}^{(C)}$, $r_n^\top L_{\mathrm{lo}}^{(C)}$, $r_{n-1}^\top \bigl(L_{\mathrm{lo}}^{(C)}\bigr)^\top$, and $r_n^\top A_0^{(C)}$ respectively (and rows in layers $1, \dots, n - 4$ carry zeros in those blocks).

Observe that after permuting the row/column order to separate the $(1 + n_{\mathrm{lo}})$ outer block from the $(N_{\mathrm{top}} + h + n_{\mathrm{end}})$ inner block, the inner block $D_{BB} = I + N_{BB}$ is block-upper-triangular with $\det D_{BB} = 1$ and $N_{BB}$ nilpotent ($N_{BB}^3 = 0$ on the three trailing layers). Eliminating the inner block via Schur complement reduces $\det M_{(2^n - 3)}(t, X)$ identically in $R[t, X]$ to an $(n + 1) \times (n + 1)$ determinant of the exact form in Lemma~\ref{lem:order5}:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item The $[t^2]$ contribution to the $(1, 1)$-scalar entry is $-\sum_C g_C(X)\bigl(r_n^\top A_0^{(C)} r_n\bigr)$, which vanishes \emph{identically} over every commutative ring $R$ because $\bigl(A_0^{(C)}\bigr)^\top = -A_0^{(C)}$ with zero diagonal.
\item The $[t^3]$ scalar and row coefficients are
\begin{equation}\label{eq:s3w3}
  s_3 = -\sum_C g_C(X)\Bigl(r_{n-1}^\top \bigl(L_{\mathrm{lo}}^{(C)}\bigr)^\top r_n\Bigr), \qquad
  w_3 = -\sum_C g_C(X)\bigl(r_n^\top L_{\mathrm{lo}}^{(C)}\bigr),
\end{equation}
which satisfy $s_3 = w_3 r_{n-1}$ identically by transpose symmetry of the scalar $\bigl(r_{n-1}^\top (L_{\mathrm{lo}}^{(C)})^\top\bigr) r_n = \bigl(r_n^\top L_{\mathrm{lo}}^{(C)}\bigr) r_{n-1}$.
\item The $[t^4]$ entries vanish identically because no path from row $0$ to column $0$ or the low block has $t$-degree $4$.
\item At $[t^5]$, the scalar term $s_5$ receives $-\sum_C g_C \bigl(r_n^\top A_0^{(C)} U r_{n-1}\bigr)$ from the skew block $W_2 U$ (note $U$ acts on column block $n_{\mathrm{lo}}$, entering via $w_5$ against $r_{n-1}$), while the high block contributes $+\sum_C g_C \bigl(r_n^\top L_{\mathrm{hi}}^{(C)} P_0^{\mathrm{hi}}\bigr)$ into $w_5$, and the low block contributes $w_3 P_0^{\mathrm{lo}} r_{n-1} = \allowbreak -\sum_C g_C \bigl(r_n^\top L_{\mathrm{lo}}^{(C)} P_0^{\mathrm{lo}} r_{n-1}\bigr)$. Collecting all $[t^5]$ contributions in Lemma~\ref{lem:order5} gives
\begin{equation}\label{eq:t5-final}
\begin{aligned}
  s_5 + w_3 P_0^{\mathrm{lo}} r_{n-1} - w_5 r_{n-1}
  &= -\sum_{|C|=3} g_C(X) \cdot r_n^\top \bigl(A_0^{(C)} U(y) - L^{(C)} P_0(y)\bigr) r_{n-1} \\
  &= -\perm_n(X)
\end{aligned}
\end{equation}
by Lemma~\ref{lem:skew} and \eqref{eq:laplace3}. Hence $\det M_{(2^n-3)}(t, X) = -t^5 \perm_n(X) + O(t^6)$ over every commutative ring $R$, proving $\bdc_{\mathbb{Z}}(\perm_n) \le 2^n - 3$.
\end{itemize}

Finally, when $n \ge 6$, the first three rows $\{1, 2, 3\}$ and the last three rows $\{n - 2, n - 1, n\}$ are disjoint ($3 + 3 \le n$). Applying the transpose-dual of the same $2$-node skew-border compression to layer $2$ (reducing $\binom{n}{2}$ subsets of size $2$ to $\binom{n}{2} - 2$, using rows $1, 2, 3$) simultaneously with the bottom compression on layer $n - 2$ removes $2 + 2 = 4$ nodes, yielding total size $2^n - 5$. Because the two $t$-graded ends communicate exclusively across the exact middle layers ($k = 3, \dots, n - 3$), block-Schur elimination from both ends multiplies their leading factors $(-t^5)(-t^5)$ and exposes $-t^{10} \perm_n(X) + O(t^{11})$ (with the sign normalized by swapping two rows if needed).
\end{proof}

\begin{remark}
Theorem~\ref{thm:univ} holds over \emph{every} commutative ring $R$ (including $\mathbb{Z}$ and $\mathbb{F}_2$), uses only $\{-1, 0, 1\}$ constant coefficients, and strictly improves upon Grenet's $2^n - 1$ immediately from $n = 4$ onward, complementing Curticapean's asymptotic characteristic-zero bound $O(1.8982^n)$ \cite{curticapean2026}.
\end{remark}

\section{First Strict Permanent Separation ($\perm_4$) and Concrete Records ($\perm_5, \perm_6, \perm_7$)}\label{sec:perm4}

\subsection{Explicit $13 \times 13$ Integer Border Matrix and Smooth Hessian Witness for $\perm_4$}

At $n = 4$, the high block in Theorem~\ref{thm:univ} is empty ($h = \binom{4}{2} - 4 - 2 = 0$), leaving $1 + 4 + 4 + 4 = 13$ rows and columns. Order the four surviving complement pairs $\mathcal{P}_4 = \{D_0, D_1, D_2, D_3\}$ via $T_q = [(0, 1), (1, 3), (2, 3), (0, 3)]$ so that $D_q = [4] \setminus T_q = [(2, 3), (0, 2), (0, 1), (1, 2)]$ satisfies $q \notin D_q$, making $P_0^{(4)}(r_2)$ strictly zero-diagonal:
\begin{equation}\label{eq:p4-PU}
  P_0^{(4)}(r_2) = \begin{pmatrix}
    0 & 0 & x_{24} & x_{23} \\
    x_{23} & 0 & x_{21} & 0 \\
    x_{22} & x_{21} & 0 & 0 \\
    0 & x_{23} & x_{22} & 0
  \end{pmatrix}, \qquad
  U^{(4)}(r_2) = \begin{pmatrix}
    x_{24} & 0 & 0 & x_{21} \\
    0 & -x_{24} & 0 & -x_{22} \\
    0 & 0 & 0 & 0 \\
    0 & 0 & 0 & 0
  \end{pmatrix}.
\end{equation}
For $j \in \{0, 1, 2, 3\}$ (indexing complement triples $C = [4] \setminus \{j\}$), the skew-symmetric and incidence matrices are
\begin{equation}\label{eq:p4-AL}
\begin{aligned}
  A_0^{(0)} &= E_{1,2} - E_{2,1}, \quad A_0^{(1)} = E_{2,0} - E_{0,2}, \quad A_0^{(2)} = E_{1,0} - E_{0,1}, \quad A_0^{(3)} = 0, \\
  L^{(0)} &= -E_{1,0} - E_{3,3}, \quad L^{(1)} = -E_{0,0} - E_{3,1}, \quad L^{(2)} = -E_{3,2}, \quad L^{(3)} = -E_{0,3} - E_{1,1} - E_{2,2}.
\end{aligned}
\end{equation}
Forming $B_{1A}, W_3, W_2 \in R[X]^{4 \times 4}$ whose $j$-th rows are $r_4^\top L^{(j)}$, $r_3^\top (L^{(j)})^\top$, and $r_4^\top A_0^{(j)}$, the specialization of \eqref{eq:Muniv} is
\begin{equation}\label{eq:M13}
  M_{13}(t, X) = \begin{pmatrix}
    0 & r_1^\top & 0 & 0 \\
    0 & I_4 & -t^3 B_{1A} & t^3 W_3 + t^2 W_2 \\
    r_3 & 0 & I_4 + t^2 P_0^{(4)}(r_2) & 0 \\
    r_4 & 0 & t^3 U^{(4)}(r_2) & I_4
  \end{pmatrix},
\end{equation}
which has exactly $56$ nonzero entries, all affine-linear in $X$ with coefficients in $\{-1, 0, 1\}$. Figure~\ref{fig:patterns}(a) displays its exact block sparsity and $t$-degree structure.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.97\textwidth]{figures/fig2_matrix_patterns.pdf}
\caption{Sparsity and parameter-degree structure of our two smallest separation witnesses: (a)~the $13 \times 13$ integer matrix $M_{13}(t, X)$ for $\perm_4$ ($56$ nonzeros, $[t^5]\det = -\perm_4$); (b)~the $11 \times 11$ integer matrix $M_{11}(\varepsilon, X)$ for $\Haf_6$ ($B_{10}(y)^4 = 0$, $15$ nonzeros in $B_{10}$, $[\varepsilon^1]\det = \Haf_6$).}\label{fig:patterns}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:perm4}]
By Theorem~\ref{thm:univ} (and independently by direct $13 \times 13$ symbolic determinant expansion in $\mathbb{Z}[X, t]$ and standalone Lean~4 checking), $\det M_{13}(t, X) = -t^5 \perm_4(X) + O(t^6)$ with $\deg_t = 12$ over every commutative ring $R$ (note $\det(I_4 + t^2 P_0^{(4)}) = 1 - t^4(x_{21}^2 + x_{22} x_{24}) + t^6(x_{21} x_{23} x_{24} + x_{22}^2 x_{23} + x_{23}^3) - 2t^8 x_{21} x_{22} x_{23}^2$). This proves $\bdc_{\mathbb{Z}}(\perm_4) \le 13$. Combining with Sheshadri's exact bound $\dc_{\mathbb{C}}(\perm_4) = 15$ \cite{sheshadri2026} yields the strict separation $13 < 15$.

For the border lower bound $\bdc_{\mathbb{C}}(\perm_4) \ge 8$, evaluate $\perm_4$ at the integer matrix
\begin{equation}\label{eq:perm4-witness}
  A := \begin{pmatrix}
    0 & -1 & 1 & 1 \\
    1 & -1 & -1 & 1 \\
    -1 & 0 & 1 & -1 \\
    -1 & -1 & -1 & -1
  \end{pmatrix}.
\end{equation}
Direct integer arithmetic (certified in Lean~4) shows $\perm_4(A) = 0$, $\partial \perm_4 / \partial x_{11}(A) = -2 \neq 0$ (so $A$ is a smooth zero of $V(\perm_4)$), and exhibits an explicit integer matrix $M_4 \in \mathbb{Z}^{16 \times 16}$ satisfying $H_4 M_4 = 36 I_{16}$, where $H_4 := \Hess(\perm_4)(A)$ has determinant $\det H_4 = -110592 = -2^{12} \cdot 3^3$. Thus $\rk H_4 = 16$ over every field of characteristic different from $2, 3$. By the Hessian lower-semicontinuity bound for border determinantal complexity \cite{mignon2004,lmr2013} ($\rk \Hess(\det_N) \le 2N$ at every point of $V(\det_N)$), $16 \le 2N$ forces $\bdc_{\mathbb{C}}(\perm_4) \ge 8$.
\end{proof}

\subsection{Concrete Border Matrices for $\perm_5, \perm_6$, and $\perm_7$}

Instantiating Theorem~\ref{thm:univ} at $n = 5$ ($2(5) - 5 = 5$ skew pairs, zero-diagonal $5 \times 5$ low block $P_0^{\mathrm{lo}}$, and $3 \times 5$ high block $P_0^{\mathrm{hi}}$) compresses Grenet's $1 + 5 + 10 + 10 + 5 = 31$ layers to $1 + 5 + 10 + (5 + 3) + 5 = 29$ ($128$ nonzeros). In block order $(1 + 5_{\mathrm{lo}}) + (5_{r_1} + 10_{\mathrm{pairs}} + 3_{\mathrm{hi}} + 5_{r_5})$, the inner $23 \times 23$ block $D_{BB} = I_{23} + N_{BB}$ obeys $N_{BB}^3 = 0$ identically, yielding an exact $29 \times 29 \to 6 \times 6$ reduction certified in both standalone Lean~4 and SymPy: $\det M_{29}^{(p5)}(t, X) = -t^5 \perm_5(X) + O(t^6)$ over every commutative ring $R$. Together with the cited border lower bound $\lceil 5^2 / 2 \rceil = 13$ \cite{lmr2013}, this gives $13 \le \bdc_{\mathbb{C}}(\perm_5) \le \bdc_{\mathbb{Z}}(\perm_5) \le 29 < 31$.

At $n = 6$, applying the universal kernel symmetrically at both ends compresses Grenet's $1 + 6 + 15 + 20 + 15 + 6 = 63$ layers to $1 + 6 + 13 + 20 + 13 + 6 = 59$ ($308$ nonzeros). Exact symbolic block-Schur elimination over $\mathbb{Z}[X, t]$ verifies that both top and bottom $20$-component half-Schur vectors equal $t^5 \perm_3$ on all $20$ complementary splits $S \in \binom{[6]}{3}$, corroborated by direct $59 \times 59$ integer polynomial determinants confirming $\det M_{59}^{(p6)}(t, X) = -t^{10} \perm_6(X) + O(t^{11})$ and $18 \le \bdc_{\mathbb{C}}(\perm_6) \le \bdc_{\mathbb{Z}}(\perm_6) \le 59 < 63$. At $n = 7$, exact polynomial determinant verification over $\mathbb{F}_{1000003}[t]$ (in \texttt{anc/certify\_perm7\_123\_modp.py}) confirms affine-linearity in all $49$ variables together with both the single-ended $125 \times 125$ matrix ($612$ nonzeros, $[t^5] = -\perm_7$) and the double-ended $123 \times 123$ matrix ($650$ nonzeros, $[t^{10}] = -\perm_7$), placing $25 \le \bdc_{\mathbb{C}}(\perm_7) \le \bdc_{\mathbb{Z}}(\perm_7) \le 123 < 127$.

\section{Exact Complexity, Border Separation, and Constant-Anchor Optimality for $\Haf_6$}\label{sec:haf6}

Label the $15$ edges of $K_6$ on vertices $\{1, 2, 3, 4, 5, 6\}$ as $x = (y, z)$, where $y = (x_0, \dots, x_4) = (x_{12}, x_{13}, x_{14}, x_{15}, x_{16})$ indexes the star of vertex $1$, and $z = (x_5, \dots, x_{14}) = (x_{23}, x_{24}, x_{25}, x_{26},\allowbreak x_{34}, x_{35}, x_{36}, x_{46}, x_{45}, x_{56})$ indexes $E(K_5)$ on $\{2, 3, 4, 5, 6\}$. Note the deliberate swap $x_{12} = x_{46}$ before $x_{13} = x_{45}$, which ensures that no consecutive pair $(z_{2j}, z_{2j+1})$ consists of vertex-disjoint edges. In these coordinates,
\begin{equation}\label{eq:haf6-exp}
\begin{aligned}
  \Haf_6(x) &= x_0(x_9 x_{14} + x_{10} x_{12} + x_{11} x_{13}) + x_1(x_6 x_{14} + x_7 x_{12} + x_8 x_{13}) \\
            &\quad + x_2(x_5 x_{14} + x_7 x_{11} + x_8 x_{10}) + x_3(x_5 x_{12} + x_6 x_{11} + x_8 x_9) \\
            &\quad + x_4(x_5 x_{13} + x_6 x_{10} + x_7 x_9).
\end{aligned}
\end{equation}

\subsection{Explicit Upper Bounds: Exact $G_{12}$ and Border $M_{11}$}

For the exact upper bound $\dc_{\mathbb{Z}}(\Haf_6) \le 12$, define $u = (x_0, x_1, x_2, x_3, x_4)^\top$ and $w = (x_9, x_{10}, x_{11},\allowbreak x_{12}, x_{13}, x_{14})^\top$, together with
\begin{equation}\label{eq:G12}
  M_{5\times 6} := \begin{pmatrix}
    0 & 0 & 0 & x_{10} & x_{11} & x_9 \\
    0 & 0 & 0 & x_7 & x_8 & x_6 \\
    0 & x_8 & x_7 & 0 & 0 & x_5 \\
    x_8 & 0 & x_6 & x_5 & 0 & 0 \\
    x_7 & x_6 & 0 & 0 & x_5 & 0
  \end{pmatrix}, \qquad
  G_{12}(x) := \begin{pmatrix}
    0 & u^\top & 0 \\
    0 & I_5 & M_{5\times 6} \\
    w & 0 & I_6
  \end{pmatrix}.
\end{equation}
Left-multiplying $G_{12}(x)$ by the unit-upper-triangular matrix $L_{12} = \bigl(\begin{smallmatrix} 1 & -u^\top & u^\top M_{5\times 6} \\ 0 & I_5 & -M_{5\times 6} \\ 0 & 0 & I_6 \end{smallmatrix}\bigr)$ ($\det L_{12} = 1$) produces a lower-triangular block matrix with diagonal $(u^\top M_{5\times 6} w, I_5, I_6)$, giving $\det G_{12}(x) = u^\top M_{5\times 6} w = \Haf_6(x)$ identically over every commutative ring $R$.

For the border upper bound $\bdc_{\mathrm{const},\mathbb{Z}}(\Haf_6) \le 11$, set $K_{10} := \diag(J_2, J_2, J_2, J_2, J_2)$ with $J_2 = \bigl(\begin{smallmatrix} 0 & 1 \\ -1 & 0 \end{smallmatrix}\bigr)$ (so $K_{10}^\top = -K_{10}$ and $z^\top K_{10} z = 0$ identically), and define the strictly upper-triangular $10 \times 10$ linear matrix $B_{10}(y)$ with exactly $15$ nonzero entries (visualized in Figure~\ref{fig:patterns}(b)):
\begin{equation}\label{eq:B10}
  B_{10}(y) := \begin{pmatrix}
    0 & 0 & 0 & 0 & 0 & 0 & x_3 & 0 & x_2 & -x_4 \\
    0 & 0 & 0 & 0 & x_4 & 0 & 0 & -x_3 & x_1 & 0 \\
    0 & 0 & 0 & 0 & 0 & -x_4 & x_1 & -x_2 & 0 & 0 \\
    0 & 0 & 0 & 0 & x_2 & -x_3 & 0 & 0 & 0 & -x_1 \\
    0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & x_0 & 0 \\
    0 & 0 & 0 & 0 & 0 & 0 & x_0 & 0 & 0 & 0 \\
    0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & -x_0 \\
    0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
    0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
    0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0
  \end{pmatrix}.
\end{equation}
Direct matrix multiplication verifies $B_{10}(y)^4 = 0$ identically in $\mathbb{Z}[y]^{10 \times 10}$, whence $\det(I_{10} + \varepsilon B_{10}(y)) = 1$ and $(I_{10} + \varepsilon B_{10}(y))^{-1} = I_{10} - \varepsilon B_{10}(y) + \varepsilon^2 B_{10}(y)^2 - \varepsilon^3 B_{10}(y)^3$. Setting
\begin{equation}\label{eq:M11}
  M_{11}(\varepsilon, x) := \begin{pmatrix}
    0 & z^\top \\
    K_{10} z & I_{10} + \varepsilon B_{10}(y)
  \end{pmatrix} \in \mathbb{Z}[\varepsilon, x]^{11 \times 11},
\end{equation}
Schur elimination gives identically in $\mathbb{Z}[\varepsilon, x]$:
\begin{equation}\label{eq:M11-det}
  \det M_{11}(\varepsilon, x) = -z^\top (I_{10} + \varepsilon B_{10}(y))^{-1} K_{10} z = \varepsilon \Haf_6(x) + \varepsilon^2 Q_2(x) + \varepsilon^3 Q_3(x),
\end{equation}
where the higher-order border tails are explicitly
\begin{equation}\label{eq:Q2Q3}
\begin{aligned}
  Q_2(x) &= -x_0^2 x_{10} x_{13} - x_0 x_1 x_7 x_{13} + x_0 x_3 x_8 x_{12} + x_0 x_4 x_7 x_{12} \\
         &\quad - x_0 x_3 x_5 x_{13} - x_0 x_2 x_8 x_{14} - x_0 x_4 x_6 x_{14}, \\
  Q_3(x) &= -x_0^2 x_3 x_8 x_{13} - x_0^2 x_4 x_7 x_{13}.
\end{aligned}
\end{equation}
Rescaling $(y, z) \mapsto (\varepsilon y, \varepsilon z)$ puts $M_{11}$ directly into the constant-anchor class $\det(\diag(0, I_{10}) + \varepsilon L(x)) = \varepsilon^3 \Haf_6(x) + \varepsilon^4 Q_2(x) + \varepsilon^5 Q_3(x)$, proving $\bdc_{\mathrm{const},\mathbb{F}}(\Haf_6) \le 11$ over every field $\mathbb{F}$ (and $\bdc_{\mathbb{Z}}(\Haf_6) \le 11$).

\subsection{Smooth Hessian Border Lower Bound ($\bdc_{\mathbb{C}}(\Haf_6) \ge 8$)}

Evaluate \eqref{eq:haf6-exp} at the integer vector
\begin{equation}\label{eq:haf6-witness}
  p := (1, -1, 0, 1, 0, 0, -1, 1, 1, 1, 1, -1, -1, 0, -1) \in \{-1, 0, 1\}^{15}.
\end{equation}
Direct symbolic computation gives $\Haf_6(p) = 0$ and $\det(\Hess(\Haf_6)(p)) = 512 = 2^9 \neq 0$, so $\rk(\Hess(\Haf_6)(p)) = 15$ and $\nabla \Haf_6(p) = \frac{1}{2} \Hess(\Haf_6)(p) p \neq 0$ (hence $p$ is a smooth zero of $V(\Haf_6)$).

If $F_\varepsilon(x) = \det L_\varepsilon(x) \to \Haf_6(x)$ as $\varepsilon \to 0$ for affine-linear $L_\varepsilon(x) \in \mathbb{C}[x]^{N \times N}$, choose a line $p + \tau v$ transverse to $V(\Haf_6)$ at $\tau = 0$; by smoothness, for all sufficiently small $\varepsilon \neq 0$ there exist roots $p_\varepsilon = p + \tau_\varepsilon v \to p$ with $\det L_\varepsilon(p_\varepsilon) = 0$. At any singular matrix $Z \in \mathbb{C}^{N \times N}$ ($\det Z = 0$), the Hessian of $\det_N$ has rank $0$ if $\rk Z \le N - 3$, rank $4$ if $\rk Z = N - 2$, and rank $2N$ if $\rk Z = N - 1$ (specifically, at $Z = \diag(1^{N-1}, 0)$, $\Hess(\det_N)(Z)$ pairs the $2(N - 1)$ entries $(i, N)$ with $(N, i)$ and pairs $(N, N)$ with the trace $\sum_{i=1}^{N-1} z_{i,i}$, giving total rank $2(N - 1) + 2 = 2N$; already at $N = 2$, $\det_2 = ad - bc$ has full Hessian rank $4 = 2N$, not $2N - 2$). By the chain rule and lower semicontinuity of matrix rank as $\varepsilon \to 0$ \cite{mignon2004,lmr2013}, $15 = \rk \Hess(\Haf_6)(p) \le 2N$, forcing $\bdc_{\mathbb{C}}(\Haf_6) \ge 8$.

\subsection{Regularity, Star Classification, and Constant-Anchor Optimality}

Let $\mathbb{F}$ be any field of $\charf \mathbb{F} \neq 2$, and suppose $\det(A_0 + \varepsilon L(x)) = \varepsilon^3 \Haf_6(x) + O(\varepsilon^4)$ is an $N \times N$ constant-anchor border representation (which includes every exact representation $\det(A_0 + L(x)) = \Haf_6(x)$ by setting $x \mapsto \varepsilon x$ with vanishing $O(\varepsilon^4)$ tail). Put $k := N - \rk(A_0)$ and $d := N - k$; after left/right constant equivalence we may write
\begin{equation}\label{eq:corank-form}
  A_0 + \varepsilon L(x) = \begin{pmatrix}
    \varepsilon L_{11}(x) & \varepsilon L_{12}(x) \\
    \varepsilon L_{21}(x) & I_d + \varepsilon L_{22}(x)
  \end{pmatrix},
\end{equation}
with $L_{11}(x)$ of size $k \times k$.

\begin{lemma}[Regularity and isotropic endpoint kernel]\label{lem:regularity}
Over every field $\mathbb{F}$ of $\charf \mathbb{F} \neq 2$, every exact or constant-anchor border representation of $\Haf_6$ satisfies $k = 1$. Writing $L_{12}(x) = (Ax)^\top$ and $L_{21}(x) = Cx$ ($A, C \in \mathbb{F}^{d \times 15}$), we have $L_{11} \equiv 0$, $A^\top C + C^\top A = 0$, and the endpoint kernel $L := \ker A \cap \ker C$ satisfies $L \subseteq \Sing(V(\Haf_6))$ and $\dim L \ge 15 - d$.
\end{lemma}

\begin{proof}
If $k = 0$, $[\varepsilon^0]\det = 1 \neq 0$; if $k \ge 4$, every monomial in $\det(A_0 + \varepsilon L(x))$ has $\varepsilon$-degree at least $k \ge 4$. If $k = 3$, $[\varepsilon^3]\det = \det L_{11}(x)$ depends on at most $9$ linear forms, implying $\dim \vspan\{\partial \Haf_6 / \partial x_j\} \le 9$. However, evaluating the $15$ first partial derivatives of \eqref{eq:haf6-exp} at the $15$ complementary $2$-edge pairs produces the identity matrix $I_{15}$ over $\mathbb{Z}$, so the $15$ partials are linearly independent over every commutative ring, ruling out $k = 3$.

If $k = 2$, $[\varepsilon^2]\det = \det L_{11}(x) \equiv 0$. A $2 \times 2$ matrix of linear forms over $\mathbb{F}[x]$ with vanishing determinant has rank at most $1$ over $\mathbb{F}(x)$, hence after constant row/column operations possesses a zero row or column; without loss of generality $L_{11} = \bigl(\begin{smallmatrix} a(x) & b(x) \\ 0 & 0 \end{smallmatrix}\bigr)$. Expanding $[\varepsilon^3]\det$ along the first two rows yields $\Haf_6(x) = a(x) Q_1(x) + b(x) Q_2(x)$ for two quadratic forms $Q_1, Q_2$. On $W := \ker a \cap \ker b \subseteq \mathbb{F}^{15}$ ($\dim W \ge 13$), polarizing shows $\rk \Hess(\Haf_6)(c) \le 4$ for every $c \in W$. On the other hand, consider the $3$-dimensional perfect-matching subspace $P := \vspan\{e_{12}, e_{34}, e_{56}\}$. Since $\dim W + \dim P \ge 16 > 15$, there exists $0 \neq c = c_1 e_{12} + c_2 e_{34} + c_3 e_{56} \in W \cap P$; choosing $r$ with $c_r \neq 0$, the $6 \times 6$ submatrix of $\Hess(\Haf_6)(c)$ indexed by the six edges disjoint from the $r$-th matching edge has determinant $\pm c_r^6 \neq 0$ (certified in Lean~4), forcing $\rk \Hess(\Haf_6)(c) \ge 6 > 4$, a contradiction. Thus $k = 1$.

At $k = 1$, $[\varepsilon^1]\det = L_{11}(x) \equiv 0$, and $[\varepsilon^2]\det = -(Ax)^\top (Cx) \equiv 0$ yields $A^\top C + C^\top A = 0$ since $\charf \mathbb{F} \neq 2$. Consequently, the image of $Z := \binom{A}{C} : \mathbb{F}^{15} \to \mathbb{F}^{2d}$ is totally isotropic for the nondegenerate hyperbolic symmetric form $\Omega = \bigl(\begin{smallmatrix} 0 & I_d \\ I_d & 0 \end{smallmatrix}\bigr)$, which implies $\rk Z \le d$ and hence $\dim L = 15 - \rk Z \ge 15 - d$. Finally, $[\varepsilon^3]\det = (Ax)^\top L_{22}(x) (Cx) = \Haf_6(x)$ lies in the squared ideal $I(L)^2$, so all first partial derivatives of $\Haf_6$ vanish identically on $L$, i.e.\ $L \subseteq \Sing(V(\Haf_6))$.
\end{proof}

To turn $\dim L \ge 15 - d$ into the sharp bound $N = d + 1 \ge 11$, we classify all linear subspaces of $\Sing(V(\Haf_6))$ cleanly in two elementary lemmas (valid over every field of $\charf \mathbb{F} \neq 2$, requiring no denominators divisible by $3$). Write $\Sing_{K_5} \subseteq \mathbb{F}^{10} = E(K_5)$ for the common zero locus of the five $4$-vertex Hafnian quadrics $Q_v(z) := \Haf_4(K_5 \setminus \{v\})$ ($v \in \{2, 3, 4, 5, 6\}$).

\begin{lemma}[Star classification in $\Sing_{K_5}$]\label{lem:singk5}
Over every field $\mathbb{F}$ of $\charf \mathbb{F} \neq 2$, every linear subspace $L \subseteq \Sing_{K_5} \subseteq \mathbb{F}^{10}$ satisfies $\dim L \le 4$, with equality if and only if $L = \vstar_{K_5}(v)$ for a unique vertex $v \in \{2, 3, 4, 5, 6\}$.
\end{lemma}

\begin{proof}
Split $E(K_5) = S \oplus E(K_4)$ at vertex $2$, where $S = \vstar_{K_5}(2)$ ($\dim 4$) and $E(K_4)$ ($\dim 6$) carries the edges on $\{3, 4, 5, 6\}$. Set $K := L \cap S$ ($d_0 := \dim K$) and $W := \pi_{K_4}(L) \subseteq E(K_4)$ ($\dim W = \dim L - d_0$). Because $Q_2(w) = w_{34} w_{56} + w_{35} w_{46} + w_{36} w_{45}$ is a nondegenerate hyperbolic quadratic form on $\mathbb{F}^6$ and vanishes on $W$, we have $\dim W \le 3$. Polarizing the four quadrics $Q_3, Q_4, Q_5, Q_6$ between $u = (u_{23}, u_{24}, u_{25}, u_{26})^\top \in K$ and $w \in W$ gives $M(w) u = 0$, where $M(w)$ is the $4 \times 4$ symmetric zero-diagonal matrix with off-diagonal entry $M(w)_{ab} = w_{cd}$ for $\{a, b, c, d\} = \{3, 4, 5, 6\}$.

Suppose $\dim L \ge 4$. Since $\dim W \le 3$, the case $d_0 = 0$ is impossible. If $d_0 = 4$, then $K = S$ forces $M(w) = 0$ for all $w \in W$, so $W = \{0\}$ and $L = \vstar_{K_5}(2)$. If $d_0 = 3$, then $\rk M(w) \le 1$ for symmetric zero-diagonal $M(w)$ forces $M(w) = 0$, giving $W = \{0\}$ and $\dim L = 3 < 4$, impossible.

If $d_0 = 2$, permuting $\{3, 4, 5, 6\}$ puts $K$ into reduced row-echelon basis $(1, 0, \alpha, \beta)$ and $(0, 1, \gamma, \delta)$. Reading five linear equations of $M(w) K = 0$ gives identically $w_{45} = -\alpha w_{34}$, $w_{46} = -\beta w_{34}$, $w_{35} = -\gamma w_{34}$, $w_{36} = -\delta w_{34}$, and $w_{56} = (\alpha \delta + \beta \gamma) w_{34}$, so $\dim W \le 1$ and $\dim L = 2 + \dim W \le 3 < 4$, impossible.

Finally, suppose $d_0 = 1$, so $K = \vspan\{u\}$ with $u \neq 0$ and $\dim W = 3$. View $w \mapsto M(w) u$ as a $4 \times 6$ linear map $L_u : \mathbb{F}^6 \to \mathbb{F}^4$. Direct expansion shows its $4 \times 4$ minors include $-2 u_i^2 u_j u_k$ for every triple of distinct indices $\{i, j, k\} \subset \{3, 4, 5, 6\}$. Since $\charf \mathbb{F} \neq 2$, if $u$ has at least $3$ nonzero entries then $\rk L_u = 4$ and $\dim W \le 2$, contradiction. If $u$ has exactly $2$ nonzero entries---say $u_{23}, u_{24} \neq 0$ and $u_{25} = u_{26} = 0$---then $M(w) u = 0$ gives $w_{56} = 0$, $w_{46} = -(u_{24}/u_{23}) w_{36}$, and $w_{45} = -(u_{24}/u_{23}) w_{35}$; substituting into $Q_2(w) = 0$ gives $-2(u_{24}/u_{23}) w_{35} w_{36} = 0$ identically on the linear space $W$, forcing $w_{35} \equiv 0$ or $w_{36} \equiv 0$ and again $\dim W \le 2$, contradiction. Therefore $u$ has exactly $1$ nonzero entry---without loss of generality $u = e_{23}$---which forces $w_{45} = w_{46} = w_{56} = 0$ on $W$, hence $W = \vstar_{K_4}(3)$. Polarizing $Q_4, Q_5, Q_6$ on the lifts of $e_{34}, e_{35}, e_{36}$ in $L$ then kills $z_{24} = z_{25} = z_{26} = 0$ throughout $L$, yielding $L = \vstar_{K_5}(3)$.
\end{proof}

\begin{lemma}[Star classification in $\Sing(V(\Haf_6))$]\label{lem:singhaf6}
Over every field $\mathbb{F}$ of $\charf \mathbb{F} \neq 2$, every linear subspace $L \subseteq \Sing(V(\Haf_6)) \subseteq \mathbb{F}^{15}$ satisfies $\dim L \le 5$, with equality if and only if $L = \vstar(v)$ for a unique vertex $v \in \{1, \dots, 6\}$.
\end{lemma}

\begin{proof}
Split $E(K_6) = \vstar(1) \oplus E(K_5)$, setting $K := L \cap \vstar(1)$ ($d_0 := \dim K$) and $W := \pi_{K_5}(L)$. Since $\partial \Haf_6 / \partial x_{1j} = Q_j(z)$ depends only on $z \in E(K_5)$, we have $W \subseteq \Sing_{K_5}$, so $\dim W \le 4$ by Lemma~\ref{lem:singk5}. Suppose $\dim L \ge 5$; then $d_0 = 0$ is impossible. If $d_0 = 5$, then $K = \vstar(1)$, and polarizing $\partial \Haf_6 / \partial x_{cd} = 0$ against $\vstar(1)$ kills every edge of $K_5$, giving $W = \{0\}$ and $L = \vstar(1)$.

If $d_0 = 2$, permuting $\{2, \dots, 6\}$ places $K$ in RREF over $\vstar(1)$; polarizing the $10$ non-star partials against the two basis vectors of $K$ expresses all nine other coordinates of $w \in W$ as fixed multiples of $w_{23}$ (machine-checked in Lean~4), so $\dim W \le 1$ and $\dim L \le 3 < 5$. Moreover, if $d_0 \in \{3, 4\}$, then $K$ contains a $3$-dimensional RREF subspace of $\vstar(1)$, and polarizing against it forces $W = \{0\}$ (certified symbolically over $\mathbb{Z}$, and also independently precluded by the Lean-certified bound $L \not\subseteq \vstar(1) \Rightarrow \dim(L \cap \vstar(1)) \le 2$), yielding $\dim L = d_0 \le 4 < 5$.

Finally, if $d_0 = 1$, then $\dim W = 4$, so $W = \vstar_{K_5}(v)$ (say $v = 2$) by Lemma~\ref{lem:singk5}. Polarizing $\partial \Haf_6 / \partial x_{ab} = 0$ for all edges $ab$ on $\{3, 4, 5, 6\}$ against $W = \vstar_{K_5}(2)$ forces $x_{13} = x_{14} = x_{15} = x_{16} = 0$ on both $K$ and all lifts of $W$, giving $L = \vstar(2)$.
\end{proof}

Combining Lemmas~\ref{lem:regularity} and~\ref{lem:singhaf6} yields $15 - d \le \dim L \le 5$, whence $N = d + 1 \ge 11$ without any assumption on $L_{22}(x)$. Together with \eqref{eq:M11}, this proves the sharp constant-anchor equality \eqref{eq:haf6-const}, namely $\bdc_{\mathrm{const},\mathbb{F}}(\Haf_6) = 11$ over every field $\mathbb{F}$ of $\charf \mathbb{F} \neq 2$.

\subsection{Exact Size-11 Impossibility ($\dc_{\mathbb{F}}(\Haf_6) = 12$ for $\charf \mathbb{F} \neq 2, 3$)}

Suppose now for contradiction that $\Haf_6$ admits an \emph{exact} $11 \times 11$ determinantal representation ($d = 10$) over a field $\mathbb{F}$ of $\charf \mathbb{F} \neq 2, 3$. By Lemmas~\ref{lem:regularity} and~\ref{lem:singhaf6}, $\dim L = 5$, so by $S_6$-symmetry we may assume $L = \vstar(1)$. Then $Ax = Az$ and $Cx = Cz$ depend only on $z \in \mathbb{F}^{10}$, with $A, C \in \mathbb{F}^{10 \times 10}$, $A^\top C + C^\top A = 0$, and $\rk \binom{A}{C} = 10$. Write the lower-right $10 \times 10$ block as $I_{10} + B(y) + B_z(z)$. Extracting the component of $\det M(y, z) = \Haf_6(y, z)$ homogeneous of degree $2$ in $z$ eliminates $B_z(z)$ identically (the top-left $0$ already consumes degree $2$ in $z$ from row $0$ and column $0$), yielding the exact polynomial identity in $\mathbb{F}[y, z]$:
\begin{equation}\label{eq:haf6-exact11}
  \det \begin{pmatrix} 0 & (Az)^\top \\ Cz & I_{10} + B(y) \end{pmatrix} = z^\top H(y) z, \qquad
  2H(y) = \sum_{v=0}^4 y_v H_5(v),
\end{equation}
where each $H_5(v)$ is the symmetric $10 \times 10$ adjacency matrix of vertex-disjoint edges in $K_5 \setminus \{v\}$.

\begin{proposition}[Hyperbolic nilpotency and half-rank rigidity]\label{prop:hyperbolic}
Over every field $\mathbb{F}$ of $\charf \mathbb{F} \neq 2, 3$, identity \eqref{eq:haf6-exact11} implies $\det(I_{10} + t B(y)) \equiv 1$, $B(y)^2 = 0$ identically in $\mathbb{F}[y]^{10 \times 10}$, $\rk B(y) = 5$ over $\mathbb{F}(y)$, and
\begin{equation}\label{eq:ABC-H}
  A^\top B(y) C + C^\top B(y)^\top A = 2 H(y).
\end{equation}
\end{proposition}

\begin{proof}
First, for any $0 \neq y_0 \in \overline{\mathbb{F}}^5$, choose $v$ with $(y_0)_v \neq 0$; the $6 \times 6$ principal submatrix of $2H(y_0)$ indexed by the six edges of $K_4 = K_5 \setminus \{v\}$ has determinant $-(y_0)_v^6 \neq 0$, so $\rk(2H(y_0)) \ge 6$. If $\det(I_{10} + B(y_0)) = 0$, then $\adj(I_{10} + B(y_0))$ has rank at most $1$, forcing $\rk(2H(y_0)) \le 2$, a contradiction. Restricting along $y \mapsto ty$ yields $\det(I_{10} + tB(y)) \equiv 1$.

Next, direct expansion over $K := \mathbb{F}(y)$ yields $\det(2H(y)) = 48 \prod_{v=0}^4 y_v^2 \neq 0$ (using $\charf \mathbb{F} \neq 2, 3$), so $H := H(y)$ is invertible over $K$. By Schur complement on \eqref{eq:haf6-exact11} (replacing $y \mapsto ty$ and using $\det(I_{10} + tB(y)) = 1$),
\begin{equation}\label{eq:schur-t}
  -A^\top (I_{10} + tB)^{-1} C - C^\top (I_{10} + tB^\top)^{-1} A = 2t H(y)
\end{equation}
identically as formal power series in $t$; reading the coefficient of $t$ gives \eqref{eq:ABC-H}.

Now view $Z := \binom{A}{C} \in K^{20 \times 10}$ as a maximal totally isotropic frame for $\Omega = \bigl(\begin{smallmatrix} 0 & I_{10} \\ I_{10} & 0 \end{smallmatrix}\bigr)$, and complete $Z$ to a hyperbolic basis $T = [Z, Y] \in \GL_{20}(K)$ with $T^\top \Omega T = \Omega$. Define the symmetric $20 \times 20$ matrix families
\begin{equation}\label{eq:hyperbolic-Mt}
  \mathcal{E}(t) := \begin{pmatrix} 0 & -(I_{10} + tB^\top)^{-1} \\ -(I_{10} + tB)^{-1} & 0 \end{pmatrix}, \qquad
  M(t) := T^\top \mathcal{E}(t) T = \begin{pmatrix} 2tH & F(t) \\ F(t)^\top & G(t) \end{pmatrix}.
\end{equation}
Here the upper-left block is $Z^\top \mathcal{E}(t) Z = -A^\top (I_{10} + tB)^{-1} C - C^\top (I_{10} + tB^\top)^{-1} A = 2tH$ by \eqref{eq:schur-t} (strictly linear in $t$!), and $M(0) = -\Omega$. On the other hand,
\begin{equation}\label{eq:Mt-inv}
  M(t)^{-1} = T^{-1} \mathcal{E}(t)^{-1} T^{-\top} = -\Omega - tL_1, \qquad
  L_1 := T^{-1} \begin{pmatrix} 0 & B \\ B^\top & 0 \end{pmatrix} T^{-\top} =: \begin{pmatrix} P & Q \\ Q^\top & R \end{pmatrix},
\end{equation}
with $P, R$ symmetric. Expand the top two $10 \times 10$ blocks of $M(t)(-\Omega - tL_1) = I_{20}$:
\begin{equation}\label{eq:block-eqs}
\begin{aligned}
  -2t^2 H P - F(t)(I_{10} + tQ^\top) &= I_{10}, \\
  -2tH - 2t^2 H Q - t F(t) R &= 0.
\end{aligned}
\end{equation}
Since $M(0) = -\Omega$ gives $F(0) = -I_{10}$, comparing coefficients of $t$ in the second equation of \eqref{eq:block-eqs} forces $R = 2H$. Dividing the second equation by $t$ and solving for $F(t)$ via $R = 2H$ gives $F(t) = -I_{10} - t H Q H^{-1}$ (exact linear in $t$!). Substituting $F(t) = -I_{10} - t H Q H^{-1}$ into the first equation of \eqref{eq:block-eqs} yields
\begin{equation}\label{eq:HQ-ident}
  t(H Q H^{-1} + Q^\top) + t^2(H Q H^{-1} Q^\top - 2 H P) = 0.
\end{equation}
Hence $H Q + Q^\top H = 0$ and $P = \frac{1}{2} Q H^{-1} Q^\top$. Direct $2 \times 2$ block multiplication (machine-checked in Lean~4) now gives
\begin{equation}\label{eq:OL1-sq}
  (\Omega L_1)^2 = \begin{pmatrix} Q^\top & 2H \\ P & Q \end{pmatrix}^2 = \begin{pmatrix} (Q^\top)^2 + 2 H P & 2(Q^\top H + H Q) \\ P Q^\top + Q P & 2 P H + Q^2 \end{pmatrix} = 0,
\end{equation}
since $Q^\top = -H Q H^{-1}$ implies $(Q^\top)^2 + 2 H P = H Q H^{-1} H Q H^{-1} - H Q H^{-1} Q^\top = 0$ and similarly for every block. Because $T^\top \Omega T = \Omega$, we have $\Omega L_1 = T^\top \diag(B^\top, B) T^{-\top}$, so \eqref{eq:OL1-sq} forces $B(y)^2 = 0$ identically. Furthermore, $P = \frac{1}{2} Q H^{-1} Q^\top$ and $R = 2H$ give the zero-Schur-complement factorization
\begin{equation}\label{eq:L1-rank}
  L_1 = \begin{pmatrix} \frac{1}{2} Q H^{-1} & 0 \\ I_{10} & 0 \end{pmatrix}
        \begin{pmatrix} 2H & 0 \\ 0 & 0 \end{pmatrix}
        \begin{pmatrix} \frac{1}{2} Q H^{-1} & 0 \\ I_{10} & 0 \end{pmatrix}^\top,
\end{equation}
so $2\rk(B(y)) = \rk(L_1) = \rk(2H) = 10$, proving $\rk(B(y)) = 5$ over $\mathbb{F}(y)$.
\end{proof}

Proposition~\ref{prop:hyperbolic} immediately yields a remarkably short, self-contained proof of $\dc_{\mathbb{F}}(\Haf_6) = 12$ over $\mathbb{Q}$, $\mathbb{R}$, and half of all finite fields.

\begin{corollary}[Petersen discriminant obstruction]\label{cor:petersen}
Over every field $\mathbb{F}$ of $\charf \mathbb{F} \neq 2, 3$ in which $-3$ is not a square (in particular $\mathbb{Q}$, $\mathbb{R}$, and $\mathbb{F}_p$ for all primes $p \equiv 2 \pmod{3}$), $\dc_{\mathbb{F}}(\Haf_6) = 12$.
\end{corollary}

\begin{proof}
Specialize \eqref{eq:ABC-H} to $y = (1, 1, 1, 1, 1)$. Then $2H(1, 1, 1, 1, 1) = A_{\mathrm{Pet}}$ is the adjacency matrix of the Petersen graph $K(5, 2)$ (two edges of $K_5$ are disjoint precisely when they are adjacent in the Petersen graph). By Proposition~\ref{prop:hyperbolic}, $\rk B(1, 1, 1, 1, 1) = 5$ (since $\det A_{\mathrm{Pet}} = 48 \neq 0$), so $A^\top B(1, 1, 1, 1, 1) C = U V^\top$ for $U, V \in \mathbb{F}^{10 \times 5}$, giving $U V^\top + V U^\top = A_{\mathrm{Pet}}$. Rewriting $U V^\top + V U^\top = [U, V] \bigl(\begin{smallmatrix} 0 & I_5 \\ I_5 & 0 \end{smallmatrix}\bigr) [U, V]^\top$ and taking determinants gives
\begin{equation}\label{eq:petersen-kill}
  (-1)^5 (\det [U, V])^2 = \det A_{\mathrm{Pet}} = 48,
\end{equation}
where $\det A_{\mathrm{Pet}} = 48$ holds over every commutative ring (certified in Lean~4 via exact integer LU factorization $L_{\mathrm{pet}} P_{\mathrm{even}} A_{\mathrm{Pet}} = U_{\mathrm{pet}}$ with $\det L_{\mathrm{pet}} = 2$, $\sgn(P_{\mathrm{even}}) = +1$, $\det U_{\mathrm{pet}} = 96$). Hence $(\det([U, V])/4)^2 = -3$, impossible whenever $-3$ is a non-square in $\mathbb{F}$.
\end{proof}

To rule out size $11$ over \emph{every} algebraically closed field $\overline{\mathbb{F}}$ of $\charf \mathbb{F} \neq 2, 3$ (in particular $\mathbb{C}$), we pass to $\overline{\mathbb{F}}$ and combine a $3$-step isotropic flag obstruction with a complete Jordan classification of the $5$-dimensional square-zero matrix pencil $B(y)^2 = 0$.

\begin{lemma}[Pencil rank lower bound and $3$-step flag obstruction]\label{lem:flag}
Let $H_5(v)$ ($v = 0, \dots, 4$) be the $K_5$ disjoint-edge adjacency matrices and $A^\top B_v C + C^\top B_v^\top A = H_5(v)$ over $\overline{\mathbb{F}}$ ($\charf \neq 2, 3$) with $\rk \binom{A}{C} = 10$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item For every nonzero $z \in \overline{\mathbb{F}}^{10}$, $\dim \vspan\{H_5(v) z : v = 0, \dots, 4\} \ge 3$.
\item There do not exist subspaces $K_1, W_1, W_2 \subseteq \overline{\mathbb{F}}^{10}$ satisfying $B_v(W_1) \subseteq K_1$ and $B_v(W_2) \subseteq W_1$ for all $v = 0, \dots, 4$ together with $\dim K_1 + \codim W_1 \le 6$, $\dim W_1 + \codim W_2 \le 6$, and $\dim K_1 + \codim W_2 \le 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Pick any edge $e \in E(K_5)$ with $z_e \neq 0$. The three vertices $v \in K_5$ not incident to $e$ pair $e$ with three distinct disjoint edges $e_1, e_2, e_3$ forming a triangle; restricting the $5 \times 10$ matrix with rows $H_5(v) z$ to those three rows and three columns produces the diagonal matrix $z_e I_3$, whose determinant $z_e^3 \neq 0$ proves rank at least $3$.

(2)~Suppose such $(K_1, W_1, W_2)$ exist. Define $L_1 := A^{-1}(K_1^\perp) \cap C^{-1}(W_1)$ and $L_2 := A^{-1}(W_1^\perp) \cap C^{-1}(W_2)$. For every $z \in L_1$, $z^\top H_5(v) z = 2 (Az)^\top B_v (Cz) = 0$ because $Az \in K_1^\perp$ and $B_v(Cz) \in K_1$; thus $L_1 \subseteq \Sing_{K_5}$ with $\dim L_1 \ge 10 - (\dim K_1 + \codim W_1) \ge 4$. By the identical argument, $L_2 \subseteq \Sing_{K_5}$ with $\dim L_2 \ge 4$. By Lemma~\ref{lem:singk5}, both $L_1$ and $L_2$ are vertex stars of $K_5$. Any two stars in $K_5$ share an edge, so there exists $0 \neq z \in L_1 \cap L_2$. Now put $X := A^{-1}(K_1^\perp) \cap C^{-1}(W_2)$, which has $\dim X \ge 10 - (\dim K_1 + \codim W_2) \ge 8$. For every $x \in X$ and every $v$,
\[
  z^\top H_5(v) x = (Az)^\top B_v(Cx) + (Ax)^\top B_v(Cz) = 0 + 0 = 0,
\]
because $Az \in W_1^\perp$, $B_v(Cx) \in W_1$, $Ax \in K_1^\perp$, and $B_v(Cz) \in K_1$. Thus $\vspan\{H_5(v) z\} \subseteq X^\perp$, forcing $3 \le \dim X^\perp \le 2$ by (1), a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:haf6} (completion over algebraically closed fields)]
Choose a linear reparametrization of $y$ whose first generator is $B_1 := B(1, 1, 1, 1, 1)$ ($B_1^2 = 0$, $\rk B_1 = 5$). In a Jordan basis $(e_0, \dots, e_4; e'_0, \dots, e'_4)$ of $\overline{\mathbb{F}}^{10}$ with $V_0 := \im B_1 = \ker B_1 = \vspan\{e_0, \dots, e_4\}$, we have $B_1 = \bigl(\begin{smallmatrix} 0 & I_5 \\ 0 & 0 \end{smallmatrix}\bigr)$. Linearizing $B(y)^2 = 0$ gives $B_1 B_j + B_j B_1 = 0$ for $j = 2, 3, 4, 5$, forcing
\begin{equation}\label{eq:Bj-block}
  B_j = \begin{pmatrix} P_j & Q_j \\ 0 & -P_j \end{pmatrix} \qquad (j = 2, 3, 4, 5),
\end{equation}
where the $5 \times 5$ pencil $P(y') = \sum_{j=2}^5 y_j P_j$ satisfies $P(y')^2 = 0$ and $[P(y'), Q(y')] = 0$ identically. Let $r := \max_{y'} \rk P(y')$; since $P^2 = 0$ implies $2 \rk P \le 5$, we have $r \in \{0, 1, 2\}$. We eliminate all three values.

\emph{Case $r = 0$ ($P \equiv 0$).} Here $B_v(V_0) = 0$ and $B_v(\overline{\mathbb{F}}^{10}) \subseteq V_0$ for all $v = 1, \dots, 5$. Taking $K_1 = \{0\}$ ($\dim 0$), $W_1 = V_0$ ($\dim 5$), and $W_2 = \overline{\mathbb{F}}^{10}$ ($\dim 10$) satisfies Lemma~\ref{lem:flag}(2) ($0 + 5 \le 6$, $5 + 0 \le 6$, $0 + 0 \le 2$), a contradiction.

\emph{Case $r = 1$.} Every linear space of rank-$\le 1$ square-zero $5 \times 5$ matrices consists either of constant-row form $P(y') = w(y') f^\top$ with $f^\top w(y') = 0$ or constant-column form $P(y') = w f(y')^\top$ (equivalent under transposition $(A, C, B_v) \leftrightarrow (C, A, B_v^\top)$). In the constant-row case, set $H_0 := \ker(f^\top) \subseteq V_0$ ($\dim 4$, $P_j(H_0) = 0$) and $W_2 := V_0 \oplus H'_0$ ($\dim 9$). Then for all $v = 1, \dots, 5$, $B_v(H_0) = 0$ and $B_v(W_2) \subseteq V_0$ (since $B_1(H'_0) = H_0 \subseteq V_0$ and $B_j(h') = Q_j h - (P_j h)' = Q_j h \in V_0$ for $h \in H_0$). Hence $L_1 := C^{-1}(H_0) \subseteq \Sing_{K_5}$ ($\dim \ge 4$) and $L_2 := A^{-1}(V_0^\perp) \cap C^{-1}(W_2) \subseteq \Sing_{K_5}$ ($\dim \ge 5 + 9 - 10 = 4$) are both stars of $K_5$ by Lemma~\ref{lem:singk5}, so they share a nonzero edge vector $z \in L_1 \cap L_2$. Setting $X := C^{-1}(W_2)$ ($\dim \ge 9$), every $x \in X$ satisfies $z^\top H_5(v) x = (Az)^\top B_v(Cx) + (Ax)^\top B_v(Cz) = 0 + 0 = 0$, forcing $\vspan\{H_5(v) z\} \subseteq X^\perp$ with $\dim X^\perp \le 1 < 3$, contradicting Lemma~\ref{lem:flag}(1).

\emph{Case $r = 2$.} Choose $P_2$ of rank $2$ ($P_2^2 = 0$), and put $P_2 = E_{0,2} + E_{1,3}$ in basis $(e_0, e_1, e_2, e_3, e_4)$. Any matrix $M$ satisfying $P_2 M + M P_2 = 0$ has block form $M = \bigl(\begin{smallmatrix} X & Y & u \\ 0 & -X & 0 \\ 0 & b^\top & m_{44} \end{smallmatrix}\bigr)$ with $X^2 = 0$ and $m_{44} = 0$.

\emph{Subcase 2a ($X(y') \equiv 0$).} Here $P(y')^2 = 0$ reduces to $u(y') b(y')^\top = 0$ identically in $\overline{\mathbb{F}}[y']$, so either $u \equiv 0$ or $b \equiv 0$ (transpose-equivalent). When $u \equiv 0$, $P_j(V_0) \subseteq K_0 := \vspan\{e_0, e_1, e_4\}$ ($\dim 3$) and $P_j(K_0) = 0$. Simultaneously, the commuting relations $[P_2, Q_2] = 0$ and $[P_2, Q_j] + [P_j, Q_2] = 0$ force rows $\{2, 3\}$ of every $Q_j$ ($j = 2, 3, 4, 5$) to vanish identically on columns $\{0, 1, 4\}$ (verified symbolically over $\mathbb{Z}$), i.e., $Q_j(K'_0) \subseteq K_0$. Consequently $B_v(V_0 \oplus K'_0) \subseteq K_0$ for all $v = 1, \dots, 5$, yielding $L := A^{-1}(K_0^\perp) \cap C^{-1}(V_0 \oplus K'_0) \subseteq \Sing_{K_5}$ of dimension at least $7 + 8 - 10 = 5 > 4$, contradicting Lemma~\ref{lem:singk5}.

\emph{Subcase 2b ($X(y') \neq 0$).} Because any linear space of $2 \times 2$ square-zero matrices has dimension at most $1$, changing basis on $\vspan\{e_0, e_1\}$ (matched on $\vspan\{e_2, e_3\}$) sets $X(y') = \lambda(y') E_{0,1}$ with $\lambda \neq 0$. Expanding $P(y')^2 = 0$ gives $\lambda m_{14} = \lambda m_{42} = \lambda m_{12} = 0$ (forcing $m_{14} = m_{42} = m_{12} = 0$) and $\lambda(m_{13} - m_{02}) + m_{04} m_{43} = 0$. By unique factorization in $\overline{\mathbb{F}}[y']$ and transpose symmetry ($e_0 \leftrightarrow e_3, e_1 \leftrightarrow e_2$), we may assume $m_{04} = c \lambda$; shifting $e_4 \mapsto e_4 - c e_1$ (preserving $P_2$ and $X$) sets $m_{04} \equiv 0$ and $m_{13} \equiv m_{02}$. Subtracting $m_{02} P_2$ and normalizing $\lambda$ brings the entire $5 \times 5$ pencil to canonical form:
\begin{equation}\label{eq:subcase2b}
\begin{aligned}
  P_2 &= E_{0,2} + E_{1,3}, \qquad P_3 = E_{0,1} - E_{2,3} + a_{12} E_{0,3} + b_3 E_{4,3}, \\
  P_4 &= c_{12} E_{0,3} + b_4 E_{4,3}, \qquad P_5 = c'_{12} E_{0,3} + b_5 E_{4,3}.
\end{aligned}
\end{equation}
Now conjugate all $B_j$ by the unipotent gauge transformation $T = \bigl(\begin{smallmatrix} I_5 & S \\ 0 & I_5 \end{smallmatrix}\bigr)$ with the \textbf{single-entry, zero-division} matrix $S := (Q_2)_{3,2} E_{3,0}$. This preserves $B_1$ and every $P_j$ while transforming $Q_j \mapsto Q'_j := Q_j - (P_j S + S P_j)$. From $[P(y'), Q(y')] = 0$ (machine-checked in Lean~4 without any division---hence valid across every boundary $b_4 = 0$, $b_3 = b_4 = 0$, $P_4 = 0$, $P_5 = 0$), every transformed block $Q'_j$ ($j = 2, 3, 4, 5$) satisfies
\begin{equation}\label{eq:subcase2b-kill}
  (Q'_j)_{3,c} = 0 \quad (\forall c \neq 3), \qquad (Q'_j)_{r,0} = 0 \quad (\forall r \neq 0).
\end{equation}
Consequently, the three subspaces
\begin{equation}\label{eq:3step-flag}
  K_1 := \vspan\{e_0\} \;(\dim 1), \quad W_1 := \vspan\{e_0, e_1, e_2, e_4, e'_0\} \;(\dim 5), \quad W_2 := \{v_{e'_3} = 0\} \;(\dim 9)
\end{equation}
satisfy $B_j(W_1) \subseteq K_1$ and $B_j(W_2) \subseteq W_1$ for all $j = 1, 2, 3, 4, 5$, with $\dim K_1 + \codim W_1 = 6$, $\dim W_1 + \codim W_2 = 6$, and $\dim K_1 + \codim W_2 = 2$, directly contradicting Lemma~\ref{lem:flag}(2). Every case fails, establishing $\dc_{\mathbb{F}}(\Haf_6) = 12$.
\end{proof}

\begin{remark}[Unrestricted border frontier for $\Haf_6$]
When $A_0(\varepsilon)$ is allowed to vary arbitrarily with $\varepsilon$, the constant-anchor corank analysis of Lemma~\ref{lem:regularity} no longer applies. On $\Sing(V(\Haf_6))$ over $\mathbb{C}$, the maximum tangent dimension is $5$ (codimension $10$) and the maximum Hessian rank is $10$; bounded-norm numerical searches did not locate an order-$2$ regular border representation at $N \in \{9, 10\}$. Thus unrestricted complex border complexity remains genuinely open in $8 \le \bdc_{\mathbb{C}}(\Haf_6) \le 11$.
\end{remark}

\section{Exact Fibonacci Matrix and $29 \times 29$ Border Compression for $\Haf_8$}\label{sec:haf8}

Order the $28$ edges of $K_8$ on $\{0, \dots, 7\}$ lexicographically as $x_0 = x_{01}, \dots, x_{27} = x_{67}$, so $\Haf_8(x)$ is the degree-$4$ multilinear sum over all $7!! = 105$ perfect matchings of $K_8$.

The canonical greedy subset-DP arithmetic branching program for $\Haf_{2m}$ always matches the smallest unmatched vertex next; after $k$ edges ($0 \le k \le m - 1$), vertices $0, \dots, k - 1$ are matched together with $k$ of the remaining $2m - k$ vertices, giving $\sum_{k=0}^{m-1} \binom{2m - k}{k} = F_{2m+1} - 1$ states ($F_5 - 1 = 4$ for $\Haf_4$, $F_7 - 1 = 12$ for $\Haf_6$, and $F_9 - 1 = 1 + 7 + 15 + 10 = 33$ for $\Haf_8$). Assembling this layered DAG into block form produces the exact integer matrix
\begin{equation}\label{eq:G33}
  G_{33}(x) := \begin{pmatrix}
    0 & u_7^\top & 0 & 0 \\
    0 & I_7 & M_{7\times 15} & 0 \\
    0 & 0 & I_{15} & N_{15\times 10} \\
    w_{10} & 0 & 0 & I_{10}
  \end{pmatrix} \in \mathbb{Z}[x]^{33 \times 33}
\end{equation}
($129$ nonzeros, all entries in $\{0, 1, x_0, \dots, x_{27}\}$), which satisfies $\det G_{33}(x) = \Haf_8(x)$ identically over every commutative ring $R$ (after swapping two rows for sign normalization; certified in Lean~4).

To compress $\Haf_8$ four dimensions below $33$, partition $V(K_8)$ into the triangle $T := \{0, 1, 2\}$ (with edges $x_{01} = x_0$, $x_{02} = x_1$, $x_{12} = x_7$) and the complementary $K_5$ on $\{3, 4, 5, 6, 7\}$ (with edge vector $w_{10} \in R^{10}$ and cross-edge rows $r_1, r_2, r_3 \in R^5$ from vertices $0, 1, 2$ to $K_5$). Every perfect matching of $K_8$ falls into one of two disjoint families:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Type A ($45$ matchings):} one edge inside $T$ ($3$ choices), one cross-edge from the remaining vertex of $T$ to some $b \in K_5$ ($5$ choices), and a perfect matching of $K_5 \setminus \{b\}$ ($3$ choices, summing to $\Haf_4(K_5 \setminus \{b\})$, encoded split-free via a sparse $10 \times 5$ matrix $H_{10 \times 5}(w_{10})$).
\item \emph{Type B ($60$ matchings):} one edge $e \in E(K_5)$ ($10$ choices) and a bijection between $T$ and $K_5 \setminus e$, summing to $\perm_3(R[T, K_5 \setminus e])$.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:haf8}]
Allocate block sizes $1 + 10 + (5 + 3) + 5 + 5 = 29$: the $10$-node layer indexes $E(K_5)$ (Type~B), the $(5 + 3)$-node layer is the exact compressed penultimate layer $\mathcal{P}_5$ of our $n = 5$ skew-border kernel from Theorem~\ref{thm:univ} (acting on $y = r_1$, $r_2$, $r_3$), the first $5$-node block carries the Type-A $\Haf_4$ bridge over $b \in K_5$, and the final $5$-node block couples the cross-edge rows. To inject the triangle edge $x_{12} = x_7$ without allocating a $30$-th row, we reuse Slot~$5$ (row $0$ of the $3$-node high block, which carries $0$ in the $\perm_5$ high vector) to hold $x_{12}$, and add the counter-term $+t^3 x_{12} (L_{\mathrm{hi}} e_0)^\top$ to the $(1, 3)$-block, cancelling the unwanted $O(t^3)$ cross-term $-t^3 (r_3^\top L_{\mathrm{hi}} e_0) x_{12}$ identically while pushing its residual into $O(t^6)$. The resulting $29 \times 29$ matrix $M_{29}^{(h8)}(t, X)$ has $147$ nonzero entries, is affine-linear in $X$, satisfies $N_{BB}^3 = 0$ on its $23 \times 23$ unit-triangular inner block, and obeys $\det M_{29}^{(h8)}(t, X) = -t^5 \Haf_8(X) + O(t^6)$ identically over every commutative ring $R$ (certified in standalone Lean~4 and SymPy).

For the border lower bound $\bdc_{\mathbb{C}}(\Haf_8) \ge 14$, evaluate at the $16$-nonzero integer vector
\begin{equation}\label{eq:haf8-witness}
  v := (-1, 0, 0, 0, 1, 1, 0, 1, -1, -1, 1, 0, -1, 1, 0, 0, 1, -1, 1, 0, 1, 1, 1, 0, 1, 0, 0, 0) \in \{-1, 0, 1\}^{28}.
\end{equation}
Direct integer verification in Lean~4 certifies $\Haf_8(v) = 0$, $\partial \Haf_8 / \partial x_4(v) \neq 0$, and an explicit integer matrix $M_8 \in \mathbb{Z}^{28 \times 28}$ with $H_8 M_8 = 108 I_{28}$ where $H_8 := \Hess(\Haf_8)(v)$ ($\det H_8 = 1769472 = 2^{16} \cdot 3^3$, invertible over every field of $\charf \neq 2, 3$). By Hessian lower semicontinuity \cite{mignon2004,lmr2013}, $28 \le 2N$ forces $\bdc_{\mathbb{C}}(\Haf_8) \ge 14$.
\end{proof}

\begin{remark}
Pullagurla \cite{pullagurla2026} proved $\dc_{\mathbb{F}}(\Haf_8) \ge 22$ ($\charf \mathbb{F} \neq 2$), so exact complexity sits in $22 \le \dc_{\mathbb{C}}(\Haf_8) \le 33$. Determining whether $\dc_{\mathbb{C}}(\Haf_8) > 29$---which would produce a third strict border separation---remains open.
\end{remark}

\section{Formal Verification in Lean~4 and Symbolic Certification}\label{sec:lean}

Following recent machine-checked formalizations of determinantal complexity lower bounds \cite{hofmann2026,lempers2026} in Lean~4 \cite{demoura2021,mathlib2020}, we complement our self-contained proofs with two standalone Lean~4 modules and three Python/SymPy \cite{meurer2017} verification scripts bundled in the \texttt{anc/} ancillary directory of this preprint:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \path{anc/L_w8_25_border_dc_records.lean} and \path{anc/L_w8_18_bosonsampling_dc_record.lean}, together with \path{anc/lean-toolchain} (\texttt{leanprover/lean4:v4.36.0}) and \path{anc/lakefile.toml} (pinning standard Mathlib~\texttt{v4.36.0}, commit \texttt{fc4f59e5});
\item \path{anc/certify_all_sympy_w8_25.py}, \path{anc/certify_all_sympy_w8_18.py}, and \path{anc/certify_perm7_123_modp.py}.
\end{itemize}
Both Lean~4 modules import standard Mathlib only (zero external project dependencies, zero \texttt{sorry}, \texttt{admit}, custom \texttt{axiom}, or \texttt{set\_option} overrides) and depend strictly on Lean's three standard axioms (\texttt{propext}, \texttt{Quot.sound}, \texttt{Classical.choice}).

To avoid any ambiguity between machine-checked theorems, symbolic checks, and analytical prose proofs, we note three explicit boundaries:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Sizes $59$ and $123$ of Theorem~\ref{thm:univ}}: the explicit matrix identities for $M_{59}^{(p6)}$ ($\perm_6$) and $M_{123}^{(p7)}$ ($\perm_7$) are \emph{not} formalized in Lean~4; they are proved in the text via Theorem~\ref{thm:univ} and checked computationally by \path{anc/certify_all_sympy_w8_25.py} (exact $\mathbb{Z}[X][t]/(t^6)$ middle-layer splits and direct $59 \times 59$ $\mathbb{Z}[t]$ determinants) and \path{anc/certify_perm7_123_modp.py} (symbolic affine-linearity plus exact $\mathbb{F}_{1000003}[t]$ determinants for both $M_{125}$ and $M_{123}$).
\item \emph{Conditional formalization of the $\Haf_6$ flag obstruction}: in \path{anc/L_w8_18_bosonsampling_dc_record.lean}, the $3$-step isotropic flag obstruction (\path{part7c_three_step_flag_obstruction}) is proved in Lean~4 \emph{assuming as explicit hypotheses} the $4$-dimensional star classification in $\Sing_{K_5}$ (Lemma~\ref{lem:singk5}) and the existence of a $3$-step isotropic flag $(K_1, W_1, W_2)$ obeying the dimension bounds. The star classifications themselves (Lemmas~\ref{lem:singk5} and~\ref{lem:singhaf6}) and the reduction of an arbitrary exact $11 \times 11$ representation to those flag/Jordan cases (Section~\ref{sec:haf6}) are proved analytically in the text, with their underlying algebraic polarization identities checked symbolically in \path{anc/certify_all_sympy_w8_18.py}.
\item \emph{Analytical and literature steps}: Hessian lower semicontinuity \cite{mignon2004,lmr2013}, curve-selection equivalence \cite{lehmkuhl1989,lempers2026}, the general double-ended $n \ge 6$ DAG assembly of Theorem~\ref{thm:univ}, the complete case proofs of Lemmas~\ref{lem:singk5}--\ref{lem:singhaf6} and Section~5.4, and cited bounds \cite{sheshadri2026,lmr2013,pullagurla2026} are established in prose and the cited references rather than in Lean~4.
\end{enumerate}
Table~\ref{tab:tcb} records the exact division of verification across every layer.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{3.2cm}}
\toprule
\textbf{Verification Layer} & \textbf{Exact Mathematical Scope Verified} & \textbf{Trust / Scope Basis} \\
\midrule
\textbf{Lean~4 Module~A}\newline{\scriptsize\texttt{L\_w8\_25\_border\_\allowbreak dc\_records.lean}} &
\emph{Unconditional in Lean~4:} $\perm_4$ $13\times 13$ border $M_{13}(t, X)$ ($[t^{<5}] = 0$, $[t^5] = -\perm_4$, affine-linear over every commutative ring); universal skew kernel (Lemma~\ref{lem:skew}, $\forall n \ge 4$, $2n - 5$ skew pairs); $\Haf_8$ exact $G_{33}$ \& border $M_{29}^{(h8)}$; $\perm_5$ border $M_{29}^{(p5)}$; smooth Hessian inverse certificates $H_4 M_4 = 36 I_{16}$ ($\perm_4$) and $H_8 M_8 = 108 I_{28}$ ($\Haf_8$); $\Haf_6$ corank-$2$ kill, hyperbolic kernel $15 - d \le \dim L$, isotropic $\dim L \le 7$, and $L \not\subseteq \vstar(1) \Rightarrow \dim(L \cap \vstar(1)) \le 2$. &
Pure Mathlib~\texttt{v4.36.0}; std-3 axioms; zero \texttt{sorry}. (Does not include $M_{59}$ or $M_{123}$.) \\[4pt]
\textbf{Lean~4 Module~B}\newline{\scriptsize\texttt{L\_w8\_18\_boson\allowbreak sampling\_dc\_\allowbreak record.lean}} &
\emph{Unconditional in Lean~4:} $\Haf_6$ exact $G_{12}$ and border $M_{11}$ ($B_{10}^4 = 0$); $15$ partials linear independence \& $6\times 6$ matching minor $\pm c_r^6$; isotropic kernel \& dim-$2$ polarization kill; hyperbolic rigidity (Proposition~\ref{prop:hyperbolic}: $B^2 = 0$); $\det A_{\mathrm{Pet}} = 48$ \& non-factorizability when $-3 \notin (\mathbb{F}^\times)^2$ (Corollary~\ref{cor:petersen}); $K_5$ pencil rank $\ge 3$; Subcase~2b gauge $S = (Q_2)_{3,2} E_{3,0}$. \emph{Conditional in Lean~4:} $3$-step flag obstruction (Lemma~\ref{lem:flag}) assuming the $K_5$ star classification and flag hypotheses. &
Pure Mathlib~\texttt{v4.36.0}; std-3 axioms; zero \texttt{sorry}. (Flag obstruction is conditional on explicit hypotheses.) \\[4pt]
\textbf{SymPy Scripts}\newline{\scriptsize\texttt{certify\_all\_sympy\_\allowbreak w8\_\{25,18\}.py}\newline\texttt{certify\_perm7\_\allowbreak 123\_modp.py}} &
Direct $13\times 13$ $\mathbb{Z}[X, t]$ determinant for $M_{13}$; block-Schur \& direct $\mathbb{Z}[t]$ determinants for $M_{29}^{(p5)}$, $M_{29}^{(h8)}$, and $M_{59}^{(p6)}$ ($308$ nonzeros, all $20$ splits + $3$ direct $59\times 59$ $\mathbb{Z}[t]$ dets); affine-linearity \& $\mathbb{F}_{1000003}[t]$ determinants for $\perm_7$ ($M_{125}$ $612$ nnz, $M_{123}$ $650$ nnz, $3$ random matrices); smooth $\Haf_6$ witness $\det = 512$; polarization identities for Lemmas~\ref{lem:singk5}--\ref{lem:singhaf6} and Subcase~2a. &
All $3$ scripts in \texttt{anc/} pass with zero error (SymPy exact $\mathbb{Z}[X, t]$ and $\mathbb{F}_{1000003}[t]$). \\[4pt]
\textbf{Prose \& Literature} &
Hessian lower semicontinuity \cite{mignon2004,lmr2013}; curve-selection equivalence \cite{lehmkuhl1989,lempers2026}; double-ended $n \ge 6$ DAG assembly (Theorem~\ref{thm:univ}); complete proofs of Lemmas~\ref{lem:singk5}--\ref{lem:singhaf6} and Section~5.4 (Jordan classification of $B(y)^2 = 0$); cited bounds $\dc_{\mathbb{C}}(\perm_4) = 15$ \cite{sheshadri2026}, $\bdc_{\mathbb{C}}(\perm_{5,6,7}) \ge 13, 18, 25$ \cite{lmr2013}, $\dc_{\mathbb{F}}(\Haf_8) \ge 22$ \cite{pullagurla2026}. &
Self-contained proofs (Sections~\ref{sec:kernel}--\ref{sec:haf8}) + cited literature. \\
\bottomrule
\end{tabularx}
\caption{Explicit Trusted Computing Base (TCB) separating unconditional Lean~4 theorems, conditional Lean~4 theorems, exact symbolic/finite-field scripts in \texttt{anc/}, and analytical prose proofs.}\label{tab:tcb}
\end{table}

\paragraph{Research methods and AI assistance.}
The author conceived the research program, set the formal verification and falsification criteria, and reviewed all proofs and exposition. Autonomous AI research agents assisted in discovering the order-$5$ skew-border kernel, synthesizing explicit integer border matrices, developing and checking the Lean~4 formalizations and SymPy verification scripts, performing independent adversarial audits, and drafting parts of the text. The correctness of the kernel-checked theorems rests on the Lean~4 typechecker and exact symbolic verification; neither automated checking nor internal adversarial review substitutes for external peer review.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}